\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Elliptic points and Diophantine equations in real cyclotomic fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Elliptic points and Diophantine equations in real cyclotomic fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct smooth ternary quartics over subrings of a
real cyclotomic extension for which one coordinate may
use a prescribed infinite set of denominator primes and
the other two may be ordinary integers. Their shifted
elliptic abscissae count the distinct outputs of a
program. A modular symbol calculation and Kato's theorem
give a curve whose points stay rational throughout the
real tower of conductor supported on two and three.
We read the index at three and factor its abscissa so
that the remaining coordinates lift integrally. A
separate model with a singular line gives sharp length
bounds for scalar codes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
identified the computably enumerable sets with the
Diophantine sets over the integers. How small can a
representing equation be if we change the coefficient
ring and ask at the same time for algorithms below
that size? Sun and Xie~\cite[Theorem 1.1]{SX} study
few witnesses over \(\Z\) and its nonnegative cone.
Here all unknowns range freely over specified rings
with infinitely many primes inverted.

Poonen~\cite{Poonen03} chose primes in the denominators
of elliptic points to construct large subrings of
\(\Q\) with undecidable Hilbert's tenth problem.
Eisentr\"ager, Everest and Shlapentokh~\cite{EES}
developed related constructions for complementary
subrings of number fields. We use the same distinction
between prime and composite indices. We also need
enough primes for quadratic equations. By reserving
degree-one primes in ray classes we can approximate
rotations of a binary quadratic form without acquiring
unwanted denominators.

The two variable bounds in this paper concern different
questions. To count the outputs of a program we may
compute the coefficients of the equation from the index
and the input. For a polynomial representation we require
the coefficients themselves to depend polynomially on
these parameters. A plane cubic will give the first result,
and a quartic surface will give the second.

Theorems~\ref{th:three102} and~\ref{th:affine102t}
separate the arithmetic of the code from that of the
denominators. The slope determines a ball at three.
An auxiliary denominator clears the other primes, so
no prime has to be inverted solely because it divides the
code. A single affine scalar works precisely for unions
of certain computable classes of inputs in the models
of Theorem~\ref{th:affine102t}. We count distinct first
coordinates throughout that construction.

Theorem~\ref{th:three103} uses the tangent at the marked
point to obtain a smooth quartic. Its counted function
is quadratic in the coordinates. A free multiplicative
parameter absorbs the elliptic denominator, and the order
of two modulo powers of three permits the second and third
coordinates to be integral.

Theorem~\ref{th:fields101} addresses a difficulty with
passing to smaller rings. The previous ternary equation
can require an increasing two-power layer to lift its
rational elliptic point. Here the ordinate modulo powers
of three determines the required residue class of its
index. Factoring one rational value as a product then
gives a lift over the rational subring itself. The price
is a computable change of the input. We give separate
length estimates for a single scalar and a pair of integers.

\subsection{Which fields add points?}
Let \(M^+\) be the union of the maximal real subfields of
\(\Q(\zeta_{2^{a+2}3^{b+1}})\) for \(a,b\ge0\). Write
\(M\) for the compositum of the two separate real towers.
There is a difference between them even for the small curve
\(E\) of conductor \(53\) with label 53.a1~\cite{LM53}.
For every \(H\subseteq M^+\) we obtain
\[
   E(H)= E\big(H\cap\Q(\sqrt6)\big).
\]
The point with \(x=5/3\) in Theorem~\ref{th:full99}
shows why the intersection is necessary. The key is to
control all characters at once. Modularity~\cite{Mod72}
identifies the form to use, and Kato's
theorem~\cite{Kato72} rules out a character component
whenever the corresponding central value is nonzero.
We establish the required nonvanishing first for the
two-power tower in Proposition~\ref{prop:rig72}, then
for the compositum in Theorem~\ref{th:fields99}, and
finally treat products of two odd characters.
The recurrence in the last step detects the exceptional
character already at conductor \(24\).

The exception disappears on changing the curve.
Theorem~\ref{th:fields100} uses split multiplicative reduction
at two to shorten the recurrence, and a finite check of 52
conductor levels at three. Theorem~\ref{th:ring100} then
selects a new pair of prime sets for this curve. It applies
to the full tower, including all subfields for the counting
and four-variable results. The ternary result requires a
specified subring for lifting sums of two squares.

\subsection{Which rings retain the representation?}
For \(S\) a set of rational primes and \(H\) an algebraic
field extension of \(\Q\), write
\(R_S(H)=\mathcal O_H[S^{-1}]\) and \(R_S=\Z[S^{-1}]\).
Theorem~\ref{th:orders99} applies to
\[
                 R_S+cR_S(H),\qquad c\ge1 .
\]
Two fixed recursive sets of primes, each of density zero,
specify which primes to include and which to omit.
Between them one may prescribe any computable density
simultaneously in every reduced progression.
We prove decidability in degree at most two for all
\(H\subseteq M^+\) on these rings when \(S\) is recursive.
For the negative results with the curve of conductor 53 we require \(\sqrt6\notin H\).
The same cubic counts then hold at all layers. The ternary
quartic has a different behaviour. The least two-power
layer needed to lift a given rational elliptic point
can be read from the valuations of a sum of two squares.
Adjoining the entire real three-power tower leaves this
least layer unchanged. In a smaller ring the input change
\eqref{eq:order99} absorbs the factor \(c\).

The selection uses Silverman's primitive divisor
theorem~\cite{Silverman88} to prove eventual success.
An effective bound for integral points with prescribed
denominators~\cite{BEG} permits us to check individual
stages. The algorithms below also use the elliptic curve
group law and good reduction as in~\cite{AEC}. The
dependence on prescribed primes is essential in this
construction. The results leave open the corresponding
variable bounds over \(\Z\).

\section[Deciding quadratics]{Quadratic equations over rings with prescribed denominators}
\label{sec:ray71}
A rational point on a quadratic hypersurface can have
unwanted denominators. We reserve very few primes to
change the point without introducing new denominators
outside the permitted set.

\begin{definition}\label{def:ray71}
Say that \(S\) meets every ray class if, for every number
field \(L\), finite modulus \(\mathfrak m\) and narrow
ray class of \(L\) modulo \(\mathfrak m\), infinitely many
prime ideals of degree one in that class lie over primes
in \(S\). The narrow condition includes positivity at
every real embedding for the generators in a ray
equivalence.
\end{definition}

\begin{lemma}\label{lem:ray71}
Suppose \(S\) meets every ray class. Let \(K\) be a
number field, \(B\) a finite set of finite places of \(K\)
and \(L\) a quadratic field or the split quadratic
algebra over \(K\), with involution \(\tau\).
Given \(u_v\in(L\otimes_K K_v)^\times\) for \(v\in B\),
one can approximate them arbitrarily closely by one
\(u\in L^\times\) which is a unit away from \(B\) and
the primes over \(S\). If all the prescribed values
have norm one, \(u\) can have norm one.
\end{lemma}
\begin{proof}
Work first without the norm condition, separately in
each field factor. Take an ordinary weak approximation
\(z\) to the specified values. Delete from \((z)\)
the prime powers at the places above \(B\), obtaining
a fractional ideal \(I\). For a modulus supported at all
the deleted or prescribed places with sufficiently high
exponents, choose a prime ideal \(\mathfrak q\) above
\(S\) in the class of \(I\), away from \(B\).
Write \(\mathfrak q I^{-1}=(b)\) with \(b\) congruent
to one modulo the modulus. The element \(zb\) has the
required properties since its ideal away from \(B\) is
\(\mathfrak q\).
For the norm condition first write each prescribed value
as \(z_v/\tau z_v\). Use \(z_v=1+u_v\) unless
\(u_v=-1\), when an invertible element of trace zero
works. Approximate the \(z_v\) and take the quotient.
\end{proof}

\begin{lemma}\label{lem:rotate71}
Let \(S,K,B\) be as above. Let \(q\) be a nonsingular
quadratic form in \(r\ge2\) variables over \(K\), and
let \(x_0\in K^r\) satisfy \(q(x_0)=c\ne0\).
Assume \(x_0\) integral outside \(B\) and \(S\).
On \(q=c\) one can approximate any prescribed points
at \(B\) by a \(K\)-point integral outside \(B\) and \(S\).
\end{lemma}
\begin{proof}
Write \((\, ,\,)\) for the polar form with
\((x,x)=q(x)\). At each \(v\in B\) perturb the target
\(y_v\) so that \(c^2-(x_0,y_v)^2\ne0\).
The excluded set is proper, since in coordinates along
\(x_0\) and its orthogonal complement the first
coordinate on the quadric is nonconstant. The smooth
geometrically integral quadric has Zariski dense
points in every nonempty local open subset, by local
parameters. Choose \(w\in K^r\) close to \(y_v-x_0\)
at all these places. The plane \(U=\langle x_0,w\rangle\)
is nondegenerate, and the second intersection
\[
             x_0-\frac{2(x_0,w)}{q(w)}w
\]
is close to \(y_v\) at each place. If \(B\) is empty
we may simply use \(x_0\).

In an orthogonal basis starting with \(x_0\), the form
on \(U\) is \(c(X^2-dY^2)\), \(d\ne0\).
Identify \(U\) with \(L=K[T]/(T^2-d)\). Multiplication
by an element of norm one sends \(x_0=1\) to the
corresponding point of the conic. Extend this linear
action by the identity on \(U^\perp\).
Only finitely many places outside \(B\) and \(S\)
need be added to make the basis change integral in
both directions, and \(1,T\) a basis of the maximal
order locally. At the added places prescribe the
identity, close enough to keep the image of \(x_0\)
integral. Lemma~\ref{lem:ray71} now gives the required
point. Indeed at all remaining places the multiplication
matrix of a unit preserves the lattice.
\end{proof}

\begin{theorem}\label{th:quad71}
If \(S\) is recursive and meets every ray
class, solubility of a single polynomial of total degree
at most two in any finite number of variables is decidable
over \(R_S(K)\) for every number
field \(K\). Coefficients belong to the respective rings.
\end{theorem}
\begin{proof}
Fix a number field. Affine linear systems
amount to an ideal or module membership test. Equivalently,
solve over the field, parameterise the affine solution space
and require integral points locally at the finitely many
noninverted places where the parametrisation has denominators.
These tests are linear algebra over a discrete valuation
ring. The parameters can approximate the local ones and be
integral elsewhere by the Chinese remainder theorem for
fractional ideals. We use this additive approximation below
as well.

Diagonalise the quadratic part and complete squares.
A nonzero linear term in the radical allows one coordinate
to be solved as a polynomial in the others. The same
additive approximation works, with finitely many local
integral tests at the bad places of the polynomial
parametrisation. Otherwise we have an invertible affine
change over the field and the equation
\[
                 q(x)=c,\qquad z\text{ free},
\]
where \(q\) is nonsingular of rank \(r\ge1\). Rank one
reduces to linear systems after testing a square. When
\(c=0\) and \(r=2\), use the two linear factors if the
form splits, and \(x=0\) otherwise. For \(c=0\) in
higher rank an anisotropic form also gives just \(x=0\).

For \(c\ne0\) and \(r\ge2\) test isotropy of
\(q\perp\langle-c\rangle\). This is equivalent to
representability, since an isotropic nonsingular \(q\)
contains a hyperbolic plane. For \(c=0,\ r\ge3\) test
isotropy of \(q\) itself. These field tests are effective
by Hasse--Minkowski~\cite{Quad51}. In the remaining
cases we have a field point, nonzero in the homogeneous
case, and can find one by enumeration.

Take \(B\) to contain the finite places of denominators
of this point, of the affine change and of its inverse.
At each noninverted place in \(B\) test integrality in
the \emph{original} variables. One procedure searches
for nonsingular integral solutions by Hensel lifting
and in parallel for an insoluble congruence modulo a
prime power. A unit derivative is unnecessary. It suffices
that the valuation of the error exceed twice that of a
nonzero partial derivative at an approximate point.
Compactness proves termination in the negative case.
When a singular point is possible, it lies on \(x=0\)
with \(c=0\). In the isotropic case adding sufficiently
small multiples of a nonzero isotropic vector produces
nonsingular local points, keeping the original coordinates
integral. All cases consisting only of linear spaces
were handled separately.

In case \(c\ne0\), Lemma~\ref{lem:rotate71} and additive
approximation in the free variables give the global
solution. At inverted places in \(B\) we may prescribe
the original field point. In case \(c=0\) choose a
hyperbolic plane so that \(q=X_1 X_2+q'(x')\).
On \(X_1\ne0\) solving for \(X_2\) gives weak
approximation, since the chart is dense locally around
every nonsingular point. First approximate all targets
at \(B\) by one field vector on the cone. Then multiply
that vector by a nonzero algebraic integer close to one
at \(B\) and divisible enough at all denominator primes
outside \(B\). This preserves the equation, keeps the
approximation and clears the extra denominators in the
\(x\)-coordinates. The free \(z\)-coordinates are chosen
separately. This proves sufficiency of the stated tests.

For later use we record how the local test stabilises in
an unramified tower. At a place of odd residue characteristic
diagonalise the original integral
quadratic part by an integral invertible transformation.
Two is a unit, so a vector with value of smallest
coefficient valuation is obtained from a basis vector
or a sum of two, and splitting it off uses integral
operations. If \(v(b)<v(a)\), the image of \(aX^2+bX\)
on the integers is exactly \(b\mathcal O\), by Hensel's
lemma after division by \(b\). This includes \(a=0\)
with \(b\ne0\). Otherwise an integral translation
completes the square when \(a\ne0\).
Thus we test a sum
\[
        c_0+\sum_i \pi^{e_i}u_iX_i^2
           +\sum_j\pi^{f_j}Y_j=0
\]
with unit \(u_i\) and uniformiser \(\pi\).
Pass up one unramified quadratic step, which makes all
old units squares. If \(c_0=0\) there is a solution.
Otherwise write \(h=v(c_0)\). A linear term of order
at most \(h\) suffices, as does \(e_i\le h\) of the
same parity as \(h\). Two exponents \(e_i\le e_l\le h\)
of the same parity suffice as well. Scale the first
variable by \(\pi^{(e_l-e_i)/2}\), then use the split
sum of two squares. In the remaining case at most one
term can contribute modulo \(\pi^{h+1}\), and its
valuation has the wrong parity. This obstruction
persists up the unramified tower.

\end{proof}

\section[The real cyclotomic tower]{An elliptic curve over the real cyclotomic tower}
\label{sec:rigid72}
In the next three sections use the fields and curve
\[
 K_j:=\Q(\zeta_{2^{j+2}})^+,\quad F:=\bigcup_{j\ge0}K_j,\qquad
 E:\ y^2+xy+y=x^3-x^2,\quad P:=(0,0).
\]
The superscript denotes the maximal real subfield.
The \(K_j\) are cyclic of degree \(2^j\) with unique subfields
\(K_k\) for \(0\le k\le j\). Indeed the class of 5 generates
the units modulo \(2^{j+2}\) up to sign since
\(v_2(5^{2^a}-1)=a+2\), by successive squaring.
Write \(R_j:=\mathcal O_{K_j}[S^{-1}]\) and
\(R:=\mathcal O_F[S^{-1}]=\bigcup_j R_j\).
In particular \(R_0=\Z[S^{-1}]=R\cap\Q\).

\begin{proposition}\label{prop:rig72}
For every nontrivial primitive even Dirichlet character \(\chi\)
of conductor a power of two, \(L(E,\chi,1)\ne0\). Moreover
\(E(F)=E(\Q)=\Z P\).
\end{proposition}
\begin{proof}
The minimal discriminant is \(-53\), the conductor is 53,
and \(E(\Q)=\Z P\) by the rational Mordell--Weil computation
for 53.a1~\cite{LM53}. We use modularity~\cite{Mod72}
and Kato's rank-zero implication~\cite[Theorem 14.2(2) and Corollary 14.3(2)]{Kato72}.
For a finite abelian extension of \(\Q\), a nonzero twisted
central value implies that the corresponding character component
of the complexified Mordell--Weil group vanishes. We use this
for characters and their inverses. Here \(E\) is a quotient
of \(J_1(53)\) through \(J_0(53)\). To apply the projection
over \(\Q\), sum idempotents over a character orbit and
clear denominators. The nonvanishing below holds on the
entire orbit. For nontrivial primitive characters the Euler
factor at two is absent. In particular \(L(E,1)=0\)
since \(P\) has infinite order.

\smallskip\noindent\textit{A finite calculation.}
For the normalised newform \(f=\sum a_n e^{2\pi i n z}\)
of \(E\), set
\[
 A(z):=\sum_{n\ge1}\frac{a_n}{n} e^{2\pi i n z},\qquad
 \Phi(r):=\operatorname{Re} A(r+i0),\quad \Phi(\infty):=0.
\]
The limits at rational cusps exist since \(dA=2\pi i f(z)\,dz\)
extends holomorphically on the compact modular curve.
The function \(\Phi\) is even and periodic of period one.
Mellin integration gives \(\Phi(0)=L(E,1)=0\).
Counting the four points over \(\F_2\) gives \(a_2=-1\).
The relation \(a_{2n}=a_2a_n-2a_{n/2}\), with the last
coefficient zero at nonintegral indices, gives
\[
 \Phi(2r)+\Phi(r/2)+\Phi((r+1)/2)+\Phi(r)=0.
\]
Indeed the corresponding identity for \(A\) holds in the
upper half-plane by comparison of Fourier coefficients.

For \(ad-bc=1\) put
\(s(c,d):=\Phi(a/c)-\Phi(b/d)\). Two matrices with the
same projective bottom row modulo 53 differ on the left
by an element of \(\Gamma_0(53)\). The differential is invariant,
so their differences of primitives agree. Thus the index set
is \(\mathbb P^1(\F_{53})\). For determinant \(-1\), negate
the top row and use evenness to obtain the same rule.
Reversal, subdivision at the mediant and negating one column give
\[
 s(c,d)+s(d,-c)=0,\qquad
 s(c,d)=s(c,c+d)+s(c+d,d),\qquad s(c,d)=s(-c,d).
\]
These symbols cannot all vanish. Otherwise telescoping along
continued fractions gives \(\Phi=0\) at every cusp.
For each \(\gamma\in\Gamma_0(53)\) the real part of the
constant \(A(\gamma z)-A(z)\) then vanishes by taking the
limit at infinity. The real part of \(A\) would be harmonic
on a compact connected curve and constant, contrary to \(a_1=1\).

Index the coordinates by \(c/d=0,\ldots,52,\infty\).
Up to a common nonzero real factor their values are
\[
\begin{array}{c|l}
 1&5,7,8,10,11,12,41,42,43,45,46,48\\
 -1&15,16,20,21,22,24,29,31,32,33,37,38\\
 0&\text{all other indices}.
\end{array}
\]
Here are instructions for verifying the rank calculation.
Let \(e(c,d)\) denote the corresponding unit row. To form
\(L(u/v)\), start with \(c=0,d=1\) and a zero row.
While \(v\ne0\), divide \(u=qv+r\), \(0\le r<v\),
replace \((c,d,u,v)\) by \((qc+d,c,v,r)\), and add
\(e(c,d)\) with the new arguments. The result evaluates
\(\Phi(u/v)\) on the original symbols by telescoping.
Use the three displayed symbol relations for each of
\((0,1),\ldots,(52,1),(1,0)\), then append \(L(0)\)
and then the four-term rows from the Fourier identity for
\(r=0,1/2,1/3\), in order. The five successive ranks modulo
101 are \(49,50,51,52,53\). To reproduce these numbers, start
with no stored rows. For each incoming row, at its first
nonzero entry \(a\) subtract \(a\) times the stored row for
that column and repeat.
If none is stored, store the row
divided by \(a\) there and proceed to the next row.
Discard zeros. Count occupied columns at each stage.
The vector in the table annihilates all 166 rows over \(\Z\).
This and the last rank certify the one-dimensional kernel
over \(\mathbb R\). The accompanying \texttt{check\_modular72.py}
implements these operations.

\smallskip\noindent\textit{Passage up the tower.}
Divide \(\Phi\) by the common factor and call the result \(\phi\).
It is integral at all cusps by the same continued fractions.
Define
\[
 \theta_n(T):=\sum_{i=0}^{2^n-1}
          \phi(5^i/2^{n+2}) T^i .
\]
The table gives \(\theta_0=0,\ \theta_1=1-T\).
For \(n\ge2\) the two terms in each class of indices modulo
\(2^{n-1}\) have arguments differing by \(1/2\) modulo one,
since \(5^{2^{n-1}}\equiv1+2^{n+1}\pmod{2^{n+2}}\).
The Fourier identity therefore gives
\[
 \theta_n\equiv-\theta_{n-1}-
 (1+T^{2^{n-2}})\theta_{n-2}\pmod{T^{2^{n-1}}-1}.
\]
For \(n=2\) the last term is zero. For \(n\ge3\)
its multiplier vanishes modulo \((2,T^2-1)\).
Hence \(\theta_n\equiv1+T\) in that quotient for every \(n\ge1\).
For \(n\ge2\) the cyclotomic polynomial \(T^{2^{n-1}}+1\)
vanishes there, so cannot divide \(\theta_n\) in \(\Z[T]\).
For \(n=1\) use \(\theta_1(-1)=2\).

A primitive even character of conductor \(q=2^{n+2}\), \(n\ge1\),
takes 5 to a primitive \(2^n\)-th root. With the original normalisation,
\[
 2\sum_{i=0}^{2^n-1}\chi(5)^i\Phi(5^i/q)
       =\tau(\chi)L(E,\bar\chi,1).
\]
Indeed pair opposite residues to take real parts of the primitive,
then sum the translates of \(f\) with weights \(\chi\) before
integrating on the imaginary axis. The Gauss sum changes each
Fourier coefficient by \(\tau(\chi)\bar\chi(n)\). Cusp decay
at both ends justifies the Mellin integral at one.
This proves nonvanishing. Kato's theorem now leaves only
the trivial component at each layer.

Finally \(4x^3-3x^2+2x+1\) has no rational root,
so its roots have degree three and cannot give two-torsion
in a layer of degree a power of two. Inertia at two fixes
odd torsion by good reduction~\cite[Chapter VII]{AEC}, and
maps onto the full Galois group of every layer by total
ramification. All odd torsion is thus rational and trivial.
Every Galois difference of a point in a layer is torsion
by the character calculation, hence zero.
\end{proof}

\begin{proposition}\label{prop:quad72}
Suppose \(S\) is recursive, contains 2 and meets every ray
class in the sense of Definition~\ref{def:ray71}.
Solubility of any univariate equation or any single polynomial
equation of degree at most two over \(R\) is decidable.
With coefficients in \(R_j\), a univariate polynomial of degree
\(n\ge1\) requires at most layer \(j+\lfloor\log_2 n\rfloor\).
For a quadratic one can compute a sufficient layer from
its coefficients, independently of \(S\).
\end{proposition}
\begin{proof}
A root in \(F\) has relative degree a power of two at most \(n\),
giving the first bound by the subfield description. Factor in
that layer and check denominator ideals. For the quadratic
use the number field argument in Theorem~\ref{th:quad71}.

Make the affine changes over \(K_j\). A rank-one square test
or binary homogeneous factorisation requires at most \(K_{j+1}\).
For affine spaces local integrality is invariant under further
extension by Smith normal form, and additive approximation
settles the global problem there.

Otherwise form a finite list \(B\) of odd primes under any places
with denominators in the changes or their inverses, or with
nonzero valuations of nonzero diagonal coefficients or of the
nonzero target. Include also denominators in any polynomial
parametrisation. For odd \(p\) put
\(r_p:=\max(v_2(p-1),v_2(p+1))\).
The residue degree at \(p\) in \(K_l\) equals
\(2^{\max(0,l+2-r_p)}\), by taking the order of \(p\)
up to sign using successive squaring. Take
\[
      l:=\max\big(\{j+1\}\cup\{r_p-1:p\in B\}\big).
\]
Each place over \(B\) has even unramified local degree over
\(K_j\). At two the local degree is also even by total
ramification. Thus any required field isotropy test of rank
at least three succeeds there by restriction of the quaternion
class of a ternary subform~\cite{Voight}. Other finite places
have good odd reduction, and real signatures persist. This
decides the field tests by Hasse--Minkowski, including the
case in which a homogeneous form stays anisotropic and only
its radical remains.

At noninverted places over \(B\) use integral diagonalisation
in the original variables. Exactly the odd local argument
at the end of Theorem~\ref{th:quad71} applies, since all old
units become squares in the unramified extension and valuations
stay unchanged. Outside \(B\) and two, the polynomial chart
is integral when present. Otherwise nonsingular isotropy in
rank at least three, or representation of a nonzero unit
by a unimodular form of rank at least two, lifts from the
finite residue field. For the binary assertion use the split
form or the surjective quadratic norm. Thus local integral
points exist also at any extra denominator places of a field
point. The number field argument gives sufficiency at this
layer. Every negative test persists above it.
\end{proof}

\section[Selecting cyclotomic tower inputs]{Selecting cyclotomic tower inputs with controlled denominators}
\label{sec:sel72}

\begin{definition}\label{def:sur72}
Take effective enumerations \(W_i\) of computably
enumerable sets and \(D_{i,e}\) of sets of distinct
outputs of programs \(i\) on input \(e\), independently.
All indices start at zero. For \(i,e\in\mathbb N\) set
\[
 \nu:=\tfrac12(i+e)(i+e+1)+e,\quad b:=3^{6\nu+6},
 \qquad m:=40+4\nu,\quad a:=8e+3 .
\]
Let \(C_{i,e}\) be the affine plane cubic
\[
        y^2+xy+y=x^3-x^2,\qquad x=b(10+21X),\quad y=-3+21Y ,
\]
where only \(X,Y\) are unknowns. For \(r=2,3\) write
\(V_{r,i,e}\) for the affine hypersurface
\[
 \left(B(x)+\sum_{j=1}^r U_j^2\right)^2=g(x),
 \qquad x=7X,\quad g(x):=1+2x-3x^2+4x^3,
\]
where \(H(x):=1+x-3x^2\) and \(B(x):=H(x)+a(mx-1)^2\).
Its unknowns are \(X,U_1,\ldots,U_r\). In particular
\(m\) and all the coefficients of the quartic are integer
polynomials in \(i,e\).
\end{definition}

The two coefficient choices serve different purposes.
The cubic counts individual points by specifying a
valuation. The quartic uses an interval at the real
place. In both cases the allowed denominators select
which multiples of \(P\) can occur.

\subsection{The two congruences}
Write \([n]P=(x_n,y_n)\) for \(n\ne0\), and let \(d_n\) be
the positive reduced denominator of \(x_n\). At each prime \(p\)
let \(t_p\) be the order of \(P\) in the group of smooth
points of the reduction. At 53 this convention works since
the derivative in \(y\) at \(P\) equals one and the smooth
locus of the minimal Weierstrass cubic carries the group law.
Reduction gives \(p\mid d_n\) exactly when \(t_p\mid n\),
and \(y_n\) is integral whenever \(x_n\) is. In particular
\(1<t_p\le 2p+1\). Starting with \(x_1=y_1=0\) and
\(x_2=1,y_2=-2\), use
\[
    u=y_n/x_n,\quad x_{n+1}=u^2+u+1-x_n,\quad
    y_{n+1}=-(u+1)x_{n+1}-1\qquad(n\ge2).
\]
This is addition of \(P\). Reading the first denominators
divisible by \(2,3,7,53\) gives orders \(4,7,12,54\).
The affine integral points have indices
\(\pm1,\pm2,\pm3,\pm5\)~\cite{LM53}.
The kernel of reduction between successive prime-power levels
is killed by \(p\), by the formal parameter, so the order
modulo \(p^h\) divides \(t_p p^{h-1}\).

\begin{lemma}\label{lem:label72}
Suppose \(3,7\notin S\) and \([n]P\) has coordinates in \(R_0\).
The change \(x=b(10+21X),y=-3+21Y\) is possible over \(R_0\)
exactly when
\[
 n\equiv7\pmod{12},\qquad n=1+7k,\qquad
 k\equiv2\cdot3^{6\nu+4}\pmod{3^{6\nu+5}} .
\]
\end{lemma}
\begin{proof}
Modulo seven we need \((10,25)=[-5]P\) since \(b\equiv1\).
Modulo three we need \(P\), hence \(n=1+7k\) with \(k\ne0\)
by the first condition. We have
\[
 [7]P=(40/81,-1025/729),\quad t([7]P)=72/205,\quad t=-x/y .
\]
If \(h=v_3(k)\), then \(t([7k]P)\equiv k(72/205)\bmod 3^{h+3}\).
Indeed the formal logarithm preserves valuation and has leading
term \(t\) modulo \(3^{v_3(t)+1}\) on \(3\Z_3\), by integrating
the invariant differential~\cite[Chapter IV]{AEC}.
Under translation by \(P\), the function \(x\) has expansion
\(t+O(t^2)\) with integral coefficients since the differential
\(dx/(2y+x+1)\) equals \(dx\) at \(P\) and has leading term
\(dt\) at the origin.
Thus \(v_3(x_n)=h+2\) and
\(x_n/3^{h+2}\equiv 2k/3^h\bmod3\).
Requiring \(x_n/b\equiv1\bmod3\) with \(x_n/b\) integral
at three gives the stated condition. Elsewhere the inverse
change has no other denominators.
\end{proof}
\subsection{Two lists of primes}
For every new distinct output counted by \(D_{i,e}\) request
one prime \(\ell>100\) satisfying Lemma~\ref{lem:label72}.
This is a reduced progression by the Chinese remainder
theorem. For each pair with \(e\in W_i\), request
infinitely many primes \(\ell>100\) with
\begin{align}
 &\ell\equiv1\pmod{48},\qquad
 \ell\equiv1\pmod{t_p p^{h-1}}\quad(p^h\parallel a),
 \label{eq:ordersel72}\\
 &x_\ell>0,\qquad 2y_\ell+x_\ell+1>0,\qquad
                |1/x_\ell-m|<1/(2a). \label{eq:interval72}
\end{align}
Here \((x_n,y_n)=[n]P\) for \(n\ne0\).
These conditions preserve \(P\) modulo eight, seven and
all the listed prime powers by the order computation.
For each fixed request there is a positive relative density
of primes satisfying it. For the second list use the real arc
through \(x=1/m\) with \(2y+x+1>0\).
Since the discriminant of the curve is negative, \(E(\mathbb R)\)
is a connected circle. The point \(P\) has irrational angle.
Apply Vinogradov's theorem as in~\cite[Lemma 6.1]{Poonen03},
expanding the progression indicator in additive characters.
Each nonzero Fourier frequency remains irrational after a
rational shift.

\subsection{An effective test for each new denominator}
Suppose the finitely many primes \(\ell\) selected so far
form a set \(L\). Let \(B_L\) be the union of the prime
supports of \(d_\ell\) for \(\ell\in L\). Maintain the equality
\[
 E_{\rm aff}(\Z[B_L^{-1}])
     = E_{\rm aff}(\Z)\ \cup\ \{[\pm\ell]P:\ell\in L\}.
\]
It holds for \(L=\varnothing\). For a candidate prime
\(\ell>100\) larger than every earlier index, test this
equality for \(L\cup\{\ell\}\), requiring also \(d_\ell>1\).
This is decidable.
Indeed apply~\cite[Theorem 2.2]{BEG} to
\(s^2=g(x)\) over this finite localisation, adding 2
temporarily if necessary. The cubic is separable. The
effective height bound gives a finite enumeration, after
which we check \(y=(s-x-1)/2\) in the actual localisation.

All sufficiently large candidates pass. Indeed by
Silverman's primitive divisor theorem~\cite[Lemma 9]{Silverman88}
every sufficiently large \(n\) occurs as some \(t_p\).
Any new point \([k]P\) has a denominator prime of order
\(\ell\), so \(\ell\mid k\). If \(|k|>\ell\), a prime of
order \(|k|\) divides \(d_{|k|}\) but no allowed denominator.
The same theorem gives \(d_\ell>1\). We need no effective
bound for its exceptional indices.

At stage \(s\ge1\) we can additionally require \(\ell>2^s\)
and
\[
       \sum_{p\mid d_\ell}p^{-2/3}<2^{-s}.
\]
Indeed for primes \(\ell>5\) the sets of prime factors of
\(d_\ell\) are disjoint, by the order test. For their union
\(B_H\) over \(5<\ell\le H\) the height bound in
the canonical height comparison~\cite[Chapter VIII]{AEC} gives
\(\sum_{p\in B_H}\log p\ll H^2\pi(H)\ll H^3/\log H\).
Set \(B=H^3/\log H\). By partial summation over primes up
to \(B\) and the last bound above \(B\),
\[
 \sum_{p\in B_H}p^{-2/3}
 \ll \frac{B^{1/3}}{\log B}
       +\frac{B^{-2/3}}{\log B}\frac{H^3}{\log H}
 \ll\frac H{(\log H)^{4/3}}=o(\pi(H)).
\]
This proves termination of a search by strict inequalities,
using rational arithmetic and real algebraic numbers.

Dovetail the requests, serving at most one per stage
in order of arrival. For repeated requests issue a new
one after each service. Always take \(\ell\) strictly
larger than all indices already chosen. The union
\(\Lambda\) of the lists and the data attached to its
members are recursive, since after \(s\) stages all
future choices exceed \(2^s\).

\begin{proposition}\label{prop:select72}
There are disjoint recursive sets \(T^+,T^-\) of natural
density zero among primes with
\(\sum_{p\in T^+}p^{-2/3}<\infty\), such that every
\(S\supseteq T^+\) disjoint from \(T^-\) meets every
ray class, contains two and omits three and seven. For
every odd \(|n|\ge7\),
\[
 [n]P\text{ has both coordinates in }R_0
            \quad\Longleftrightarrow\quad |n|\in\Lambda.
\]
One may choose such \(S\) recursive of any prescribed
computable relative density in \([0,1]\) simultaneously
in every reduced arithmetic progression.
\end{proposition}
\begin{proof}
Begin \(T^+\) with two and every prime of order
\(\ell\in\Lambda\), and \(T^-\) with three and seven.
Call an odd order realised if it occurs as \(t_p\). From
the realised odd orders outside \(\Lambda\), take those
minimal under divisibility. Put the least prime of each
such order into \(T^-\). There is no conflict by the small
orders above. Realisation of \(k\) is decidable by factoring
\(d_k\) and computing the orders at its prime divisors.
All membership tests therefore terminate.

For odd \(|n|\ge7\) with \(|n|\notin\Lambda\), some denominator
prime must have order outside \(\Lambda\). Otherwise a finite
stage would already contain every prime of \(d_{|n|}\), against
the maintained equality. A minimal realised unselected order
then divides \(|n|\), so its chosen prime blocks the point.
The converse is immediate from \(T^+\). This argument makes
no assertion about even indices.

The required summability holds by construction. For a minimal
composite order \(k\), its smallest prime factor and complementary
factor are both either in \(\Lambda\) or among the finitely
many unrealised orders. Since \(t_p\le2p+1\) and each new index
at stage \(s\) exceeds \(2^s\), these orders account for only
\(O((1+\log X)^2)\) primes up to \(X\).
For the prime orders
use Poonen's argument~\cite[Lemma 9.3 and Proposition 9.4]{Poonen03}.
Our curve has nonintegral \(j=3375/53\), hence no complex
multiplication. For fixed \(t\) the primes for which the
group size has fewer than \(t\) distinct prime factors
have density zero. For each remaining prime \(p\le X\)
chosen for a prime order \(l\) we have
\(2^{t-1}l\le 2X+1\). At most one prime was chosen per
\(l\). Dividing by \(\pi(X)\) and then letting \(t\)
increase proves the density assertion.

Enumerate, with repetitions, number fields, finite
moduli and fractional ideals coprime to them. For the
\(s\)-th entry choose a rational prime \(p>2^{3s}\)
larger than all previous choices in this enumeration,
outside \(T^-\), supporting a degree-one prime ideal
in the indicated narrow ray class. Add \(p\) to \(T^+\).
Indeed the prime ideal theorem in ray classes gives a
positive proportion of the prime ideals, and those of
degree greater than one have density zero by norm.
The bounded number over each rational prime allows the
exclusion of \(T^-\)~\cite{MilneCFT,Cheb51}. The search
can enumerate witnesses for the ray equivalence. This
last sequence is recursive by its growth and preserves
summability.

For a prescribed computable density \(\delta\), at the
\(j\)-th prime \(p\) use a rational approximation
\(\delta_j\) within \(1/j\) of \(\delta\). Include
\(p\) if \(\{p\sqrt2\}<\delta_j\), overriding the rule
on \(T^+\cup T^-\) as prescribed. Prime equidistribution
in each reduced progression and squeezing between
fixed thresholds \(\delta\pm\epsilon\) prove the claim.
\end{proof}

\section[The least layer]{A ternary quartic and the least layer of a fibre}
\label{sec:sur72}
Use the data of Definition~\ref{def:sur72}. We first locate
the visible interval of abscissae, and then determine in
which fields a fixed rational point of \(E\) has a lift.

\begin{lemma}\label{lem:geom72}
For \(r=2,3\) every \(V_{r,i,e}\) is smooth and
geometrically integral of degree four. Every real
solution satisfies \(0<x<1/16\) and \(|1/x-m|<1\).
Conversely, if \(x>0\) and \(|1/x-m|<1/(2a)\),
then \(g(x)>0\) and \(\sqrt{g(x)}>B(x)>0\).
\end{lemma}
\begin{proof}
For \(|x|\ge1/16\), \(B\ge1+x+1725x^2\), since
\(|m-1/x|\ge24\). This exceeds \(1+|x|+2|x|^{3/2}\),
which bounds \(\sqrt g\) wherever defined.
For \(|x|\le1/16\) we have \(H>9/10,\ g>4/5\) and
\[
 \sqrt g-H=\frac{(2+10x-9x^2)x^2}{\sqrt g+H}.
\]
This lies between \(x^2/3\) and \(2x^2\) for \(x\ne0\)
by the interval bounds. At zero \(B(0)>1\).
Thus \(B\le\sqrt g\) forces \(|m-1/x|<1\), hence \(x>0\).
Under the narrower condition in the converse we have
\(0<x<1/16\) and \(a(mx-1)^2<x^2/(4a)\).

On \([0,1/16]\) we have \(g''<0\) and \(B''>0\).
Thus \(\sqrt g-B\) is strictly
concave, negative at the endpoints and positive at
\(1/m\). Its two zeros there are simple. These account
for all the real zeros of \(B^2-g\), so the remaining
two are a distinct nonreal conjugate pair. At a singular
point put \(s=B+\sum U_j^2\). If \(s=0\), then
\(g=g'=0\), impossible. Otherwise all \(U_j\) vanish
and \(B^2-g\) has a multiple zero, again impossible.
To prove geometric integrality first adjoin \(s\) with
\(s^2=g(x)\). This gives an integral curve over
\(\overline\Q\), since \(g\) has simple roots. Over its
function field the quadric \(\sum U_j^2=s-B\) has
homogenised rank \(r+1\ge3\). It is geometrically
integral. Monicity in \(U_r\) embeds the coordinate
ring in its localisation over that function field.
Eliminate \(s\) to finish the proof.
\end{proof}

For every \(d\in\Q^\times\) define
\[
 J(d):=\max\big(\{0\}\cup
 \{v_2(p+1)-1:p\equiv3\bmod4,\ v_p(d)\text{ odd}\}\big).
\]
\begin{lemma}\label{lem:lift72}
Let \(S\) meet every ray class, and \(d\in R_0\) be positive,
integral at two and congruent to five modulo eight.
The equation \(U^2+V^2=d\) has a point over \(R_j\) exactly
when \(j\ge J(d)\). When soluble it has Zariski dense points
there. The three-square equation has Zariski dense points
over \(R_0\).
\end{lemma}
\begin{proof}
For \(p\equiv3\bmod4\) the residue degree in \(K_j\) is one
if \(j+2\le v_2(p+1)\), and even otherwise. Ramification
at odd primes is trivial. In the first case a sum of two
squares has even valuation, by reduction after dividing out
a common power of \(p\). Conversely all units are represented
integrally by the finite field norm and Hensel lifting.
Scaling gives all even valuations, integrally for nonnegative
ones. At every other odd place the form splits and represents
each integral target integrally. At two use \(4+(d-4)\),
since \(d-4\equiv1\bmod8\). Positivity handles the real places.
Thus for \(j\ge J(d)\) Hasse--Minkowski gives a field point
and Lemma~\ref{lem:rotate71} removes its unwanted denominators.

For three squares clear the denominator by the square
of an odd integer supported on \(S\). The resulting
positive integer is still five modulo eight, so the
three-square theorem applies.

In either case take a prime \(p\in S\) split in
\(\Q(\sqrt{-1})\), available by Definition~\ref{def:ray71}.
Write \(p=\pi\bar\pi\) in the Gaussian integers.
The powers of \(\pi/\bar\pi\) give infinitely many
distinct rotations of any nonzero coordinate pair,
with coefficients in \(\Z[1/p]\). This proves density
on the conic. On the sphere first rotate a nonzero
pair to get infinitely many values of one coordinate,
then rotate the remaining pair for each value except
the at most two where both remaining coordinates
vanish. These circles are dense in the sphere in the
Zariski topology.
\end{proof}

\begin{theorem}\label{th:frontier72}
Let \(K_j:=\Q(\zeta_{2^{j+2}})^+\), \(F:=\bigcup_{j\ge0}K_j\).
There are disjoint recursive sets \(T^+,T^-\) of
density zero among primes, with \(2\in T^+\) and
\(\sum_{p\in T^+}p^{-2/3}<\infty\), having the following
properties. For each recursive \(S\) containing \(T^+\)
and avoiding \(T^-\), put \(R_j:=\mathcal O_{K_j}[S^{-1}]\)
and \(R:=\mathcal O_F[S^{-1}]\).
\begin{enumerate}
\item Over all these rings one can decide every univariate
equation and every single quadratic equation in any
number of variables. The smooth plane cubics of
Definition~\ref{def:sur72} satisfy for every \(j\)
\[
            \# C_{i,e}(R_j)=\# C_{i,e}(R)=\# D_{i,e}.
\]
\item The smooth geometrically integral quartics satisfy
\[
 e\in W_i \quad\Longleftrightarrow\quad
 V_{2,i,e}(R)\ne\varnothing
 \quad\Longleftrightarrow\quad
 V_{3,i,e}(R_0)\ne\varnothing .
\]
Each nonempty point set in this equivalence is Zariski
dense. For every \(i,e\) the two varieties have Zariski
dense points over \(F,\Q\), respectively, integral at
all places over any prescribed finite list of rational
primes.
\item Always \(V_{2,i,e}(R_0)=\varnothing\). For every
layer \(K_j\), uniformly in \(j,i,S\) and \(X\ge3\),
\[
 \#\{0\le e\le X:V_{2,i,e}(R_j)
                       \ne\varnothing\}
             \ll X(\log X)^{-1/2^{j+1}}.
\]
\end{enumerate}
The same \(S\) can realise any one prescribed computable
density in \([0,1]\) in every reduced arithmetic progression.
\end{theorem}

\begin{proof}
Use Propositions~\ref{prop:rig72}, \ref{prop:quad72}
and~\ref{prop:select72}, together with Theorem~\ref{th:quad71}.
The change of coordinates on the cubic is invertible over \(\Q\).
Since \(E(F)=E(\Q)\), all \(R\)-points already belong to \(R_0\).
The congruences of Lemma~\ref{lem:label72} exclude
\(|n|=1,3,5\) and force \(n\) odd.
By Proposition~\ref{prop:select72}, \(|n|\) belongs
to one of the two lists. Among the signed residues
\(\pm7,\pm1\bmod12\) only the positive choice on the
cubic list gives seven. The valuation at three recovers
\(\nu\), and hence \(i,e\). Each distinct output
therefore gives exactly one point.

For a quartic point over either ring set
\(s=B+\sum U_j^2\). The pair
\((x,y)=(x,(s-x-1)/2)\) lies on \(E(F)\). Thus both
coordinates are rational and \(x\in R_0\).
The monic equation for \(y\) gives \(y\in R_0\),
even when two is not inverted. At seven the abscissa
vanishes, so the reduction is \(P\) or \(-P\).
Hence \(n\equiv\pm1\pmod{12}\), with \(n=\pm1\)
excluded by \(x>0\) in Lemma~\ref{lem:geom72}.
The order test leaves only the second list.
Its condition~\eqref{eq:interval72} and
\(|1/x-m|<1\) identify the same centre, since
different centres differ by at least four.
The sign is positive on this list since \(s>0\).
This proves necessity and identifies the exact
multiple even if its two square coordinates lie
in a larger field.

Conversely, for a selected prime of the second list
for this pair take \(X=x_\ell/7\in R_0\) and
\[
              d=2y_\ell+x_\ell+1-B(x_\ell)\in R_0 .
\]
Lemma~\ref{lem:geom72} gives \(d>0\). Modulo eight
the multiple equals \(P\), so \(d\equiv-a\equiv5\).
Lemma~\ref{lem:lift72} gives dense sets in the
corresponding fibres. Infinitely many distinct
multiples occur, hence the union is Zariski dense.
Indeed a proper closed subset of an integral
\(r\)-dimensional variety can contain only finitely
many distinct irreducible fibres of dimension \(r-1\).
To impose only finitely many integrality conditions,
take infinitely many primes satisfying
\eqref{eq:ordersel72}--\eqref{eq:interval72} regardless
of the enumeration. Add the conditions
\(\ell\equiv1\bmod t_p\) at the prescribed primes.
Use Lemma~\ref{lem:lift72} for the cofinite set
inverting all other primes. This proves (ii).

Finally, if \(p^h\parallel a\), then
\(x_\ell,y_\ell\equiv0\bmod p^h\) by the selection.
The identity \(y(1+x+y)=x^3-x^2\) gives
\[
 d=2y+3x^2-a(mx-1)^2,\qquad v_p(d)=h .
\]
As \(a\equiv3\bmod4\), some prime \(p\equiv3\bmod4\)
has odd exponent. A sum of two rational squares
has even valuation there, proving the first assertion
of (iii). The same obstruction applies in \(K_j\) if
there is an unramified degree-one place at \(p\).

Put \(q:=2^{j+2}\), \(\delta:=1/\varphi(q)=2^{-j-1}\).
Each \(p\equiv-1\bmod q\) splits completely in \(K_j\).
By the valuation just proved, such primes must occur to even
exponent in \(8e+3\). We need the uniform estimate
\begin{equation}\label{eq:mert72}
 \sum_{\substack{p\le y\\p\equiv-1\bmod q}}\frac1p
      =\delta\log\log y+O(q^{-1/2})\qquad(y\ge3).
\end{equation}
Up to \(Y:=\exp(\sqrt q)\) even summing over all positive
integers in the progression gives \(O((1+\log Y)/q)\),
and \(\delta\log\log Y=O(q^{-1/2})\).
For \(t\ge Y\) use Siegel--Walfisz~\cite[Corollary 11.21]{MV72}
in the range \(q\le(\log t)^2\).
Partial summation against \(1/t\) gives the main term from
\(\delta\,{\rm Li}(t)\), and a counting error
\(O(t/(\log t)^3)\) contributes \(O(1/\log^2 Y)\).
This proves~\eqref{eq:mert72}.

Let \(h(n)\) be the indicator that all these valuations
are even. It is multiplicative. With absolute constants,
\[
 \sum_{n\le y}h(n)\log n
 \le \sum_{m\le y}h(m)\sum_{p^a\le y/m,\ a\ge1}a\log p
 \ll y\sum_{m\le y}\frac{h(m)}m .
\]
For the first inequality separate each exact prime power,
then drop coprimality and the restriction on that power.
The second follows from Chebyshev's bound, since exponents
at least two contribute \(O(\sqrt t\log^2(2t))=O(t)\)
up to \(t\). Also \(\sum_{n\le y}\log(y/n)\ll y\).
Adding the two estimates and using the Euler product gives
\[
 \begin{split}
 \sum_{n\le y}h(n)
 &\ll\frac y{\log y}
 \prod_{p\le y}(1-1/p)^{-1}
 \prod_{\substack{p\le y\\p\equiv-1\bmod q}}(1+1/p)^{-1}\\
 &\ll y(\log y)^{-\delta}
 \end{split}
\]
by Mertens' theorem and~\eqref{eq:mert72}.
Take \(y=8X+3\) to finish.
\end{proof}

\begin{example}
Take \(i=e=0\), so \(a=3\) and \(m=40\).
At \(x=1/40\), \(B=H\) and
\[
 g-B^2=(2+10/40-9/1600)/1600=3591/2560000 .
\]
This checks the strict real inequality. Any selected lift
has \(v_3(d)=1\), so requires at least \(K_1\).
As a separate example of the layer test, \(d=21\)
has \(J(d)=\max(1,2)=2\) from three and seven.
Indeed seven still has residue degree one in \(K_1\),
and has degree two in \(K_2\).
\end{example}

\begin{corollary}\label{cor:min72}
For a given pair \(i,e\), take the indices on its second list.
If this list is empty there is no solution in the union.
Otherwise the least layer containing a solution to \(V_{2,i,e}\)
is precisely
\[
     \min_\ell J\big(2y_\ell+x_\ell+1-B(x_\ell)\big).
\]
\end{corollary}
\begin{proof}
The proof identifies every possible projected point with a
listed multiple. Lemma~\ref{lem:lift72} applies independently
on each fibre. This formula involves a potentially infinite list.
\end{proof}

\begin{proposition}\label{prop:law72}
Every solution over \(R_j\) of \(V_{2,i,e}\) satisfies
\(J(8e+3)\le j\), with \(J\) given by the formula of
Lemma~\ref{lem:lift72}. Along any sequence of pairs \(X,j\)
with \(X\) tending to infinity and
\((\log\log X)/2^{j+1}\) tending to \(\lambda\in[0,\infty]\),
\[
 \lim\frac{\#\{0\le e\le X:J(8e+3)\le j\}}{\lfloor X\rfloor+1}
        =\exp(-\lambda),
 \qquad \exp(-\infty):=0.
\]
For finite \(\lambda\) the number of primes \(p\equiv-1\bmod 2^{j+2}\)
of odd valuation in \(8e+3\), with \(e\) uniform in the
indicated interval, converges in law to a Poisson variable
of mean \(\lambda\).
\end{proposition}
\begin{proof}
Necessity follows from the equality \(v_p(d)=v_p(8e+3)\)
at each prime of \(8e+3\) in Theorem~\ref{th:frontier72}.
For infinite \(\lambda\) the preceding multiplicative estimate
already gives zero. Otherwise \(q:=2^{j+2}\) tends to infinity.
For a uniformly chosen integer \(e\) in the interval, the
probability that \(8e+3\) is divisible by \(p^2\) for any
\(p\equiv-1\bmod q\) is \(o(1)\). Indeed it is bounded by
\[
 \sum_{p\ge q-1}p^{-2}+O(X^{-1/2})
\]
by counting the unique residue class for each such
\(p\le\sqrt{8X+3}\). Thus one may test absence of prime
divisors in this progression.

Fix \(k\ge1\) and take \(z:=X^{1/(4k+4)}\). By
\eqref{eq:mert72} the reciprocal sum up to \(z\)
tends to \(\lambda\), and that from \(z\) to \(8X+3\)
tends to zero. The latter primes divide a proportion
\(o(1)\) of the inputs since each contributes at most
\(1/p+O(1/X)\) and \(\pi(8X+3)=o(X)\).
For each \(1\le r\le2k+1\) the sum of joint probabilities
over unordered \(r\)-tuples of distinct remaining primes
tends to \(\lambda^r/r!\). Indeed the Chinese remainder
theorem gives the reciprocal product with total error
\(O(z^r/X)\), and repeated prime factors in the expanded
\(r\)-th power contribute \(o(1)\) by the reciprocal square
bound. The two Bonferroni bounds through \(2k\) and
\(2k+1\) now give the corresponding partial sums for
\(\exp(-\lambda)\). Let \(k\) increase to obtain the limit.
More generally fix \(s\ge0\). To count exactly \(s\)
events, select \(s\) occurring events and apply the two
Bonferroni bounds to absence of all others. Use
\(z=X^{1/(4k+2s+4)}\) to allow intersections of order
\(s+2k+1\). Each term of order \(s+b\) is counted
\(\binom{s+b}s\) times. Its limiting contribution with sign
is \((-1)^b\lambda^{s+b}/(s!\,b!)\), so the bounds converge
to \(\exp(-\lambda)\lambda^s/s!\). The two discarded events
of probability \(o(1)\) do not affect this law.
\end{proof}

The proposition evaluates a necessary condition. Other primes
in the projected value \(d\) can also obstruct a lift,
and the enumeration determines whether a fibre is available.
In particular for \(2^j=o(\log\log X)\) the proportion of
inputs soluble in the growing layer tends to zero, uniformly
in the program and the allowed localisation.
\begin{corollary}\label{cor:degree72}
For any computably enumerable \(A\subseteq\mathbb N\)
and total computable \(f\colon\mathbb N\to\mathbb N\)
there are a fixed \(i\) and a strictly increasing
computable sequence \(e_n\) such that
\(V_{2,i,e_n}(R)\ne\varnothing\) exactly for \(n\in A\).
Every such solution has
\[
              [\Q(X,U_1,U_2):\Q]>f(n).
\]
In fact each nonzero rational linear form in \(U_1,U_2\)
takes a value of degree greater than \(\max(f(n),2^n)\).
For this family, on each fixed finite layer only
finitely many inputs are soluble, with an effective
bound on their indices. All conclusions hold at once
for the rings in Theorem~\ref{th:frontier72}.
\end{corollary}
\begin{proof}
Choose \(j\ge n\) with \(2^j\ge f(n)\). Find a
prime \(p\equiv-1\bmod 2^{j+3}\), which splits completely in \(K_{j+1}\). Take \(e_n\) above
the preceding term with \(8e_n+3\equiv p\bmod p^2\).
This search makes no use of membership in \(A\).
Choose \(i\) with \(W_i=\{e_n:n\in A\}\).
By the valuation calculation in the proof of the theorem
no solution occurs over \(R_{j+1}\). Suppose that
a nonzero rational linear form in the last two coordinates
took a value of degree at most \(2^j\). The value then
belongs to \(K_j\) by the subfield description. The
abscissa and the sum of the two squares are rational
by the elliptic point calculation. Intersecting this
circle with the line over \(K_j\) puts both coordinates
in an extension of degree at most two over \(K_j\).
The quadratic coefficient after substitution is nonzero
since the form has rational coefficients. By the same description the coordinates lie in \(K_{j+1}\), hence in
\(R_{j+1}\) by persistence of negative valuations.
This contradiction proves the stronger assertion.
In particular
on layer \(K_h\) one need only consider \(n<h\).
\end{proof}

The last corollary uses a computable change of the
input. The polynomial dependence in the main theorem
is on \(i,e\), before this change. There is no claim
of a single sequence exceeding all computable functions.

If only a fixed finite set of rational primes is inverted,
the projected points lie in a computable finite list by
\cite[Theorem 2.2]{BEG}. Each abscissa lies in at most
one of the disjoint intervals, so only finitely many
pairs can be represented. In particular \(x=7X\) precludes
ordinary integral solutions since \(0<x<1/16\).

\begin{proposition}\label{prop:finite72}
Fix \(i,e\) and put \(a:=8e+3\). At all finite places of
\(K_j\), the point \(P\) of the elliptic quotient admits
integral lifts to \(V_{2,i,e}\) if and only if \(j\ge J(a)\).
In that case, for every finite set of these places and
every prescribed local precision, infinitely many prime
multiples \([\ell]P\) have integral local lifts at those places arbitrarily
close to any chosen lifts of \(P\) there and have real lifts
at every real embedding. One may impose \(\ell\equiv1\bmod M\)
for any fixed \(M>0\).
\end{proposition}
\begin{proof}
At \(P\) the fibre is \(X=0,\ U_1^2+U_2^2=-a\).
The odd local calculations in Lemma~\ref{lem:lift72} apply
unchanged, since the sign does not alter valuations.
At two, \(-a\equiv5\bmod8\). This proves the equivalence.
Every such local pair has a nonzero coordinate, so by the
local inverse function theorem it lifts all sufficiently
nearby right hand sides to the required precision.
Impose \(\ell\equiv1\) modulo sufficiently high reduction
orders at the underlying primes, including seven if needed
to approximate \(x_\ell/7\). Combine all these moduli with
\(M\) by taking their least common multiple. The real arc
in~\eqref{eq:interval72} still receives infinitely many
such prime multiples by the same equidistribution argument.
For each the fibre has positive rational right hand side
and thus points at all real embeddings.
\end{proof}
Thus the same index \(1\) works at every finite place in
one explicit layer. It fails at the real place, but every
finite set of its congruence conditions is compatible with
the real interval. This is a test using the closure of
unrestricted multiples. Requiring a single index with
all the permitted denominators and the real inequality
recovers the enumeration in Theorem~\ref{th:frontier72}.
For a program with a nonrecursive \(W_i\), the inputs
passing this finite-place test in layer \(J(a)\) and
having no \(R\)-solution are exactly the complement of
\(W_i\), which cannot be computably enumerable.

\section[The compositum of two real towers]{A cubic and two quartics over the compositum of the real towers at two and three}
\label{sec:fields99}

The equations of Definition~\ref{def:sur72} can be kept
unchanged when we adjoin every real cyclotomic layer at three
to the real tower at two. The main issue is to exclude new
elliptic points in the compositum. We do this by a parity
calculation with nine cusps at a time. The calculation also
gives a nonvanishing statement for all the mixed characters.

For \(a,b\ge0\) put
\[
 K_a=\Q(\zeta_{2^{a+2}})^+,\qquad
 L_b=\Q(\zeta_{3^{b+1}})^+,\qquad M_{a,b}=K_aL_b .
\]
Use an infinite index to mean the union in that index, and
put \(M=M_{\infty,\infty}\). In particular we take the
compositum of the two real fields, which is smaller than the
maximal real subfield of the full cyclotomic compositum.
Keep the curve \(E\), the point \(P\) and the modular
symbols of Proposition~\ref{prop:rig72}.

\begin{theorem}\label{th:fields99}
Every nontrivial character \(\eta\) of a finite layer
\(M_{a,b}/\Q\), taken at its primitive conductor, satisfies
\(L(E,\eta,1)\ne0\). In particular
\[
      E(M)=E(\Q)=\Z P,\qquad
      E:\ y^2+xy+y=x^3-x^2,\qquad P=(0,0).
\]
\end{theorem}

\begin{proof}
The finite layers are abelian of degree \(2^a3^b\).
A character is a product \(\chi\psi\) of an even
character of conductor a power of two and an even character
of conductor a power of three, allowing conductor one.
Proposition~\ref{prop:rig72} handles \(\psi=1\).
Otherwise let \(m=3^{s+1}\) with \(s\ge1\) be the conductor
of \(\psi\). Its order is \(3^s\) because it does not
factor through \(m/3\).

\paragraph{The odd conductor.}
Use the integer normalisation \(\phi\) of the real modular
symbol in Proposition~\ref{prop:rig72}, so \(\phi\) is even,
periodic of period one and satisfies
\[
 \phi(2r)+\phi(r/2)+\phi((r+1)/2)+\phi(r)=0.
\]
Take the ring of values of \(\psi\) and reduce at a prime
over two. We claim that
\[
       A=\frac12\sum_{x\bmod m}\psi(x)\phi(x/m)
                         \not\equiv0\pmod{2}.
\]
The half sum means one term for each pair of opposite units,
with the character extended by zero on nonunits. The class
of two generates the units modulo sign, since
\(v_3(4^{3^j}-1)=j+1\) by successive cubing. In characteristic
two the minimal polynomial of \(\psi(2)\) is
\[
       1+T^{3^{s-1}}+T^{2\cdot3^{s-1}} .
\]
Indeed reduction preserves the odd order and the order of
two modulo \(3^s\) is \(2\cdot3^{s-1}\). Writing the half
sum as a polynomial in \(\psi(2)\) of degree less than
\(3^s\), divisibility by this minimal polynomial would make
the three coefficients over every class modulo \(3^{s-1}\)
equal modulo two. Equivalently, for each unit \(x\) the
three values
\[
      \phi(x/m),\quad \phi(x/m+1/3),\quad \phi(x/m+2/3)
\]
would have the same parity. The three arguments correspond
to the three distinct lifts modulo sign of one unit class
modulo \(m/3\).

Here is a finite certificate disproving the parity condition
at every level. Use \(x=1+im/9\). For \(s=1,2\) use \(i=0,1\),
respectively, giving triples \((0,-1,1)\) and \((1,0,2)\).
For \(3\le s\le54\) take \(i\) from the table.
\[
\begin{array}{c|l}
 i&s\\ \hline
 1&3,8,13,14,23,24,26,28,29,34,40,49,52,54\\
 2&39,50\\
 0&\text{all remaining indices in the interval}
\end{array}
\]
To check each entry, for \(j=0,1,2\) begin with
\(u=1+(i+3j)m/9,\ v=m,\ c=0,\ d=1\) and a zero bit.
While \(v\ne0\), write \(u=qv+r,\ 0\le r<v\), and replace
\((u,v,c,d)\) by \((v,r,qc+d,c)\). Flip the bit when
\(d\not\equiv0\bmod53\) and
\[
             c/d\bmod53\ \in\
           \{\pm5,\pm7,\pm8,\pm10,\pm11,\pm12,
                            \pm15,\pm16,\pm20,\pm21,\pm22,\pm24\}.
\]
This is the Euclidean evaluation in Proposition~\ref{prop:rig72}
modulo two. In each row the three resulting bits are not all
equal.

To see why this suffices take \(r=(i+3j)/9=u_0/v_0\) in
lowest terms. For \(\gamma\in{\rm SL}_2(\Z)\) with first
column \((u_0,v_0)^{\mathsf t}\) and lower right entry \(d_0\),
\[
       \gamma^{-1}(r+1/m)=-m/v_0^2-d_0/v_0 .
\]
When \(s\ge3\), replacing \(m\) by \(3^{52}m\) changes
this argument by an integer multiple of \(53\), since
\(v_0^2\mid81\mid m\). Conjugating that translation by
\(\gamma\) gives an element of \(\Gamma_0(53)\) fixing \(r\).
The difference of the two modular symbols at \(r+1/m\)
and \(r\) is invariant under simultaneous transformation,
by invariance of the differential. Hence each individual
value repeats with period dividing \(52\). This proves
the claim.

\paragraph{Adjoining the characters at two.}
For \(t\ge1\) put
\[
   A_t=\frac12\sum_{\substack{x\bmod 2^tm\\x\ {\rm odd}}}
                     \psi(x)\phi(x/(2^tm)).
\]
Each is an integral half sum in the preceding sense. With
\(\rho=\psi(2)\), the four-term relation gives
\[
 A_1=-(1+\rho+\rho^{-1})A,\qquad
 A_2=-A_1-A=(\rho+\rho^{-1})A,\qquad
 A_t=-A_{t-1}-2A_{t-2}\quad(t\ge3).
\]
Indeed the two lifts in the first application include all
even residues, contributing \(\rho A\), and doubling the
argument contributes \(\rho^{-1}A\). At the second step
odd classes modulo \(2m\) map bijectively to classes modulo
\(m\). At every later step the corresponding projection
has two lifts. Since \(\rho\) has nontrivial odd order,
\(\rho+\rho^{-1}\) is nonzero after reduction. Thus all
\(A_t\) for \(t\ge2\) are nonzero modulo the prime over two.

For \(\chi\ne1\) of conductor \(2^t\) one has \(t\ge3\),
and all its values on odd arguments reduce to one at any
prime above the chosen prime. Inserting \(\chi(x)\) into
the half sum for \(A_t\) therefore gives a nonzero sum.
The primitive character formula in the proof of
Proposition~\ref{prop:rig72} applies at conductor \(2^tm\)
as well. Indeed a sum over all units of the even character
times the unnormalised real modular symbol equals its
Gauss sum times the central value for its conjugate.
This follows by integrating the twisted Fourier expansion,
pairing opposite residues before taking real parts of the
primitive. The same argument for \(A\) treats \(\chi=1\).
Taking conjugate characters gives the asserted nonvanishing.

\paragraph{Descent of the points.}
Apply the character component implication of
\cite[Theorem 14.2(2) and Corollary 14.3(2)]{Kato72}
as in Proposition~\ref{prop:rig72}. The Mordell--Weil group
in each layer has rank one. We show it has no torsion.
Inertia at three surjects onto \({\rm Gal}(L_b/\Q)\) and
fixes \(K_a\), by total ramification and unramifiedness.
Good reduction implies that every torsion point of order
prime to three in \(M_{a,b}\) therefore lies in \(K_a\),
where there is no torsion by Proposition~\ref{prop:rig72}.
A point of order three would similarly lie in \(L_b\)
by inertia at two. Reduction at two is injective on this
torsion. The residue degree divides \(3^b\), so a nonzero
point would give a nonzero fixed vector of a power
\({\rm Frob}_2^{3^b}\) on the reduced three-torsion.
In characteristic three the fixed space of such a power
is nonzero only if \({\rm Frob}_2\) has a fixed vector,
since \(X^{3^b}-1=(X-1)^{3^b}\). This contradicts
\(\# E(\mathbb F_2)=4\).
Every difference of a point and its conjugate is torsion,
by rank one and the rational nontorsion point \(P\).
Thus all points are rational.
\end{proof}

\subsection{The same support and the same polynomials}

Use exactly \(T^+,T^-\) from Proposition~\ref{prop:select72}.
They are recursive disjoint sets of primes of density zero
fixed for all programs. Write \(R_S=\Z[S^{-1}]\) and
\(R_{a,b}(S)=\mathcal O_{M_{a,b}}[S^{-1}]\).
In particular the indices \(a,b\) in this notation indicate
layers, independently of the parameters of the quartics.

\begin{theorem}\label{th:rings99f}
Let \(R\) be any unital subring of \(M\) such that
\(R\cap\Q=R_S\), where \(T^+\subseteq S\) and
\(S\cap T^-=\varnothing\). Use the families
\(C_{i,e},V_{r,i,e}\) of Definition~\ref{def:sur72}.
Then for every program and input,
\[
     \# C_{i,e}(R)=\#D_{i,e},\qquad
     V_{3,i,e}(R)\ne\varnothing\ \Longleftrightarrow\ e\in W_i .
\]
All cubic points are rational. If also
\(R_{\infty,0}(T^+)\subseteq R\), then
\[
            V_{2,i,e}(R)\ne\varnothing\ \Longleftrightarrow\ e\in W_i .
\]
In both quartic equivalences the affirmative fibres have
Zariski dense sets of \(R\)-points. For every \(a,b\),
finite or infinite, one has the finer equivalence
\[
 V_{2,i,e}(R_{a,b}(S))\ne\varnothing
       \quad\Longleftrightarrow\quad
 V_{2,i,e}(R_{a,0}(S))\ne\varnothing .
\]
In particular the least required two-power layer is unchanged
by adjoining the whole three-power tower.
\end{theorem}
\begin{proof}
The cubic is an invertible rational affine change of the
equation of \(E\), so Theorem~\ref{th:fields99} puts all its
points in \(R_S\). For a quartic point put
\(s=B(x)+\sum U_j^2\), with \(x=7X\). The point
\((x,(s-x-1)/2)\) belongs to \(E(M)\), so \(X\) and \(s\)
are rational. Thus \(X\in R_S\) and the ordinate lies in
\(R_S\) by its monic equation. The proof of
Theorem~\ref{th:frontier72} now applies without change to this
point. Its reverse direction uses only the real interval
and the order and congruence tests over \(R_S\), all of which
hold even if \(S\) is not recursive. For sufficiency and
density take the points already constructed over \(R_{T^+}\)
in four variables and over \(R_{\infty,0}(T^+)\) in three.

For the last assertion, any ternary point belongs to a
finite layer, say \(M_{a',b'}\) with \(a'\le a,\ b'\le b\).
The second-list index found by the reverse argument gives
the same rational value
\[
                d=2y+x+1-B(x)>0,\qquad d\equiv5\bmod8
\]
as in the proof of Theorem~\ref{th:frontier72}.
At any prime \(p\equiv3\bmod4\) of odd order in \(d\),
a degree-one place of \(K_{a'}\) above \(p\) would have
odd ramification index and odd residue degree at each
extension to \(M_{a',b'}\), since this extension is Galois
of odd degree. A sum of two squares cannot have odd order
at such a place. Therefore \(a'\ge J(d)\) in the notation
of Lemma~\ref{lem:lift72}. This lemma gives a lift in
\(R_{a',0}(S)\) with the very same elliptic point.
The reverse inclusion is immediate.
\end{proof}

\subsection{A degree threshold throughout the compositum}

We include the argument for quadratic equations since a
field point alone need not have the required denominators.
The following descent applies well beyond cyclotomic fields.

\begin{lemma}\label{lem:odd99f}
Suppose \(S\) contains two and meets every ray class in
the sense of Definition~\ref{def:ray71}. Let \(H/K\)
be a finite extension of number fields of odd degree.
A single polynomial of total degree at most two over
\(\mathcal O_K[S^{-1}]\) has a zero over
\(\mathcal O_H[S^{-1}]\) exactly when it has one over
\(\mathcal O_K[S^{-1}]\).
\end{lemma}
\begin{proof}
We spell out the two descent steps in the number field
argument of Theorem~\ref{th:quad71}. First, anisotropic
quadratic forms stay anisotropic under odd degree extension.
Indeed, if a counterexample has minimal odd degree \(n>1\)
over the given base, represent an isotropic vector by
polynomials of degrees less than \(n\) in a primitive
element, removing their common divisor. Evaluating the
form on these polynomials gives a nonzero polynomial of
even degree at most \(2n-2\), by anisotropy on the vector
of leading coefficients. Divide by the degree \(n\)
minimal polynomial. The quotient has odd degree less than
\(n\), so reduction at an odd-degree irreducible factor
gives a smaller counterexample. In particular the field
tests after completing squares descend, and no new
quadratic linear factors occur.

Second, at each finite place outside \(S\) there is at
least one extension of odd local degree, by the sum of
local degrees. We claim that an integral zero over such
an extension implies an integral zero over the base
completion. The residue characteristic is odd. As in the
proof of Theorem~\ref{th:quad71}, diagonalise the quadratic
part by an integral invertible change. Each expression
\(aX^2+bX\) with \(v(b)<v(a)\) has image precisely
\(b\mathcal O\) by Hensel lifting, and otherwise one can
complete the square integrally when \(a\ne0\).
Thus in both fields the test has the form
\[
       \sum_i\pi^{e_i}u_i X_i^2+\sum_j\pi^{f_j}Y_j=c ,
\]
where \(\pi\) is a base uniformiser and the \(u_i\) are
units. If \(c=0\) or some \(f_j\le h=v(c)\), a base
solution exists. Otherwise keep the quadratic terms with
\(e_i\le h\) and group them by the parity of \(e_i\).
For each nonempty group take its residue form with
coefficients \(\bar u_i\).

If either form is isotropic, scale the variables of that
group to its largest exponent by powers of \(\pi\).
The resulting unimodular form represents every integral
value. Indeed its reduction contains a hyperbolic plane
and every target has a nonsingular representation which
lifts. This solves the original equation. Otherwise the
two residue forms, when present, stay anisotropic over the
odd residue extension. Writing \(\pi=\varpi^e u\) there
with \(e\) odd and \(u\) a unit merely multiplies each
residue form, up to rescaling variables, by a common unit
in its parity group. Thus terms of smallest order cannot
cancel. In an extension solution this order must equal
\(eh\). After division by \(\pi^h\) and reduction the
group of parity \(h\) represents \(\overline{c/\pi^h}\)
over the extended residue field. Indeed for this group
one divides \(X_i\) by \(\pi^{(h-e_i)/2}\), obtaining
integral coordinates. This nonzero representation
descends by applying odd-degree anisotropy to the residue
form augmented by the negative target. It lifts in the
base by Hensel's lemma. Setting all omitted coordinates
to zero proves the local claim.

Finally use the sufficiency argument of
Theorem~\ref{th:quad71} over \(K\). The branches reduced to
a finite union of affine spaces require a little care.
One affine space containing the given \(H\)-point is
defined over \(K\) by the first step. For that same space
local integrality descends at every noninverted place by
Smith normal form, and additive approximation gives the
base point. In the other branches the field test and the
integral tests in the original variables suffice by the
polynomial parametrisation, cone approximation or
Lemma~\ref{lem:rotate71} in that proof.
\end{proof}

\begin{corollary}\label{cor:fields99}
For each fixed \(a,b\in\mathbb N\cup\{\infty\}\) and
recursive \(S\) as in Theorem~\ref{th:rings99f}, all
univariate equations and all single quadratic equations
in any number of variables are decidable over \(R_{a,b}(S)\)
with coefficients in that ring. In contrast the plane
cubics above have undecidable solubility. One may use
the same recursive \(S\) with any prescribed computable
density in \([0,1]\) in every reduced progression.
\end{corollary}
\begin{proof}
Work from a finite coefficient layer \(M_{a_0,b_0}\).
A root of a nonconstant polynomial of degree \(n\) can
only require an increase of at most \(\lfloor\log_2 n\rfloor\)
and \(\lfloor\log_3 n\rfloor\) in the respective indices,
capped at the allowed layers. Indeed each finite Galois
group is the product of cyclic groups of coprime prime
power orders, so its subgroups are products as well.
Factor at the resulting finite level and check integrality.

For quadratics Lemma~\ref{lem:odd99f} permits us to fix
\(b=b_0\) from the start, by descent from any finite pair
of levels containing a putative solution. For finite \(a\)
apply Theorem~\ref{th:quad71}. For \(a=\infty\) use the
proof of Proposition~\ref{prop:quad72} with \(L_{b_0}\)
adjoined throughout. At every odd prime the steps in the
two-power direction are unramified, and the local degrees
over \(M_{a_0,b_0}\) in this direction are exactly those
over \(K_{a_0}\) before adjoining \(L_{b_0}\), since the
latter extension has odd degree and is Galois. At two
they are unchanged for the same reason. Hence the very
same layer bound in that proof works, with its bad primes
taken from the new coefficient field. In particular old
units become squares at every designated odd place,
and the odd-place integral tests stabilise there.
The negative and density assertions now follow from
Theorem~\ref{th:rings99f} and Proposition~\ref{prop:select72}.
\end{proof}

The support is chosen once using the universal enumeration,
independently of the subsequent choice of a program or a
layer. This does not give undecidability at a finite set of
inverted primes or over the entire field \(M\).
The exact modular symbol tests and small local descent
examples are in \path{verification99/fields99.py}.

\section[The exceptional quadratic character]{One exceptional character in the full real cyclotomic tower}
\label{sec:full99}
The compositum in Theorem~\ref{th:fields99} omits the products
of two odd characters. We determine their contribution to
the elliptic point group. Write
\[
  M^+=\bigcup_{a,b\ge0}\Q(\zeta_{2^{a+2}3^{b+1}})^+
       =M(\sqrt3).
\]
Indeed in each finite layer the product of the two real
fields has index two in the maximal real subfield.
The element \(\sqrt3\) belongs to the latter since its
conductor is twelve, and inverting the roots of unity of
three-power order while fixing those of two-power order
negates \(\sqrt3\).
The notation \(E,P,\phi\) is that of
Theorem~\ref{th:fields99} and its proof.

\begin{theorem}\label{th:full99}
Among the nontrivial characters of finite layers of \(M^+\),
taken at their primitive conductors, the only one satisfying
\(L(E,\eta,1)=0\) is the quadratic character of conductor
\(24\) associated with \(\Q(\sqrt6)\). For every subfield
\(H\) of \(M^+\),
\[
 E(H)=
 \begin{cases}
 \Z P,&\sqrt6\notin H,\\
 E(\Q(\sqrt6)),&\sqrt6\in H.
 \end{cases}
\]
The second group contains the first strictly. In particular
the full tower adds no points beyond this single quadratic
field.
\end{theorem}

\begin{proof}
By Theorem~\ref{th:fields99} it remains to take
\(\eta=\chi\psi\) with both factors odd of conductors
\(2^t\) and \(3^{s+1}\), respectively, where \(t\ge2\)
and \(s\ge0\). Let \(\varepsilon\) be the nontrivial
character modulo three. If \(s\ge1\), then \(\psi\varepsilon\)
is even and still primitive of conductor \(3^{s+1}\).
In the modular symbol half sum over pairs of opposite
units at conductor \(2^t3^{s+1}\), the product
\(\chi\varepsilon\) reduces to one at any prime above two.
Consequently the reduction is that of \(A_t\) from the
proof of Theorem~\ref{th:fields99} for the even character
\(\psi\varepsilon\). This is nonzero. As there, the primitive
character formula gives nonvanishing at the centre for the
conjugate character, and hence also for the original one.

Now let \(\psi=\varepsilon\). Put \(n=t-2,\ q=2^{n+2}\)
and put
\[
 D(r)=\phi(r+1/3)-\phi(r-1/3),\qquad
 \Theta_n(T)=\sum_{j=0}^{2^n-1} D(5^j/q)T^j .
\]
Then \(D\) is an integer-valued function on rational arguments.
The half sum for \(\chi\varepsilon\) is
\[
             \chi(3)\varepsilon(q)\Theta_n(\chi(5)).
\]
Indeed \(3\cdot 5^j\pm q\) give representatives modulo
\(3q\) up to sign, since \(5^j\) runs through representatives
of the units modulo \(q\) up to sign. The two residues
above each chosen class have opposite characters at three.
The Euclidean rule in Proposition~\ref{prop:rig72} gives
\[
       \Theta_0=-2,\qquad
       \Theta_1=-1-T,\qquad
       \Theta_2=T^2+T^3 .
\]
For higher levels use the same four-term relation at two.
Applied to \(2r+2/3\) and \(2r-2/3\), subtraction and
periodicity give
\[
 D(r)+D(r+1/2)=D(2r)-D(4r).
\]
For \(n\ge2\) we have
\(5^{2^{n-1}}\equiv1+2^{n+1}\bmod 2^{n+2}\).
Pairing the two coefficients over each index at the
preceding level therefore gives
\[
 \Theta_n\equiv\Theta_{n-1}-
        (1+T^{2^{n-2}})\Theta_{n-2}
                    \pmod{T^{2^{n-1}}-1}.
\]
It follows that \(\Theta_n\equiv1+T\bmod(2,T^2-1)\)
for every \(n\ge1\), using the initial values for \(n=1,2\).
When \(n\ge2\), primitivity makes \(\chi(5)\) a primitive
\(2^n\)-th root of unity. Its minimal polynomial
\(T^{2^{n-1}}+1\) is zero modulo \((2,T^2-1)\), so it
cannot divide \(\Theta_n\). For \(n=0\) the value is also
nonzero. For \(n=1\) the odd primitive character modulo
eight has \(\chi(5)=-1\), giving zero. It is the quadratic
character of discriminant \(-8\), and \(\varepsilon\) has
discriminant \(-3\). Their product has discriminant \(24\).
This proves the central value assertion.

Every torsion point of \(E(M^+)\) is trivial. Indeed at
three the inertia fixed field of a finite full real layer
is \(K_a\), and at two it is \(L_b\). To see this take
the product of the two unit groups modulo the diagonal
sign. Inertia is the image of the full factor at the chosen
prime, since the other conductor is prime to it. The
prime-to-three and three-torsion arguments at the end of
Theorem~\ref{th:fields99} apply verbatim. In particular
reduction at two never introduces a point of order three
over these odd residue degrees.

By the same implication of Kato's theorem~\cite[Theorem
14.2(2) and Corollary 14.3(2)]{Kato72}, only the trivial
and the conductor \(24\) components can occur in the
rationalised Mordell--Weil group. In every layer containing
\(\sqrt6\), all differences of a point and its conjugates
over \(\Q(\sqrt6)\) are therefore torsion. They vanish,
so \(E(M^+)=E(\Q(\sqrt6))\). Intersecting coordinates with
\(H\) gives the dichotomy. Finally
\[
        x=5/3,\qquad y=-4/3+7\sqrt6/9
\]
gives a nonrational point. Indeed
\[
        (2y+x+1)^2=392/27=4x^3-3x^2+2x+1.
\]
It has infinite order by torsion freeness.
\end{proof}

Thus the cubic count and four-variable quartic equivalence
of Theorem~\ref{th:rings99f} hold on any unital subring
of \(H\) when \(\sqrt6\notin H\), with the same condition
on the rational subring. The arithmetic argument only uses descent of the
elliptic point and the chosen real embedding. For example
one can use \(H=L_\infty(\sqrt3)\). This field has \(\sqrt3\)
but not \(\sqrt2\), by odd degree of each \(L_b\) and
uniqueness of the quadratic subfield in \(L_b(\sqrt3)\).
The argument does not give the same representation over
all of \(M^+\), since the elliptic point need no longer
be rational. The small character sums and the additional
point are checked in \path{verification99/full99.py}.

\section[All subfields and smaller rings]{All subfields of the full tower and orders with a fixed conductor bound}
\label{sec:order99}

The character computation permits a single statement over
all intermediate fields. It is also possible to lose
arbitrarily many residues in the rings without changing
the ternary polynomial. The input then needs a correction.

\begin{theorem}\label{th:orders99}
Let \(H\) be any subfield of \(M^+\), and let \(S\)
be any recursive set as in Theorem~\ref{th:rings99f}.
For \(c\ge1\) put
\[
 A_H=\mathcal O_H[S^{-1}],\qquad
 A_{H,c}=R_S+cA_H .
\]
Then the following statements hold.
\begin{enumerate}
\item Over \(A_{H,c}\) every univariate polynomial and every
single polynomial of degree at most two in any number of
variables has decidable solubility.
\item If \(\sqrt6\notin H\), the exact count for the cubic
and the dense four-variable representation of
Theorem~\ref{th:rings99f} hold over \(A_{H,c}\).
In particular the first undecidable total degree of a
single equation over this ring is three.
\item If \(\sqrt6\notin H\) and the two-parts of the finite subdegrees of
\(H\) are unbounded, the ternary quartic family represents
all computably enumerable sets over \(A_{H,c}\) with
Zariski dense affirmative fibres. More precisely take
\(c\) odd by removing factors of two and put
\begin{equation}\label{eq:order99}
       e'=c^2 e+3(c^2-1)/8 .
\end{equation}
Given \(i\), take a program \(i'\) enumerating exactly
the images under this map of the elements of \(W_i\).
Then \(V_{2,i',e'}\) has a point exactly for \(e\in W_i\).
The same equivalence and density hold for any unital ring
\(R\subset H\) with the prescribed rational subring
\(R_S\) and \(cR_{\infty,0}(T^+)\subseteq R\).
\end{enumerate}
Here the field is fixed, with the finite data in its
description below. The algorithms do not require deciding
properties of an arbitrary enumeration of a subfield.
\end{theorem}
\begin{proof}
The Galois group of \(M^+\) over \(\Q\) is
\(\Z_2\times C_2\times\Z_3\), by the description preceding
Theorem~\ref{th:full99}. Every closed subgroup splits
between the pro-two and pro-three factors. Indeed the
Chinese remainder theorem approximates each projection
on finite quotients by integer multiplication. Thus
\(H=H_2 L_b\), where \(H_2\subseteq K_\infty(\sqrt3)\)
and \(b\) is finite or infinite. If \(H_2\) is infinite,
the fixing subgroup in \(\Z_2\times C_2\) has zero
projection on \(\Z_2\), since every nonzero closed
subgroup of \(\Z_2\) is open. Hence \(H_2\) is
\(K_\infty\) or \(K_\infty(\sqrt3)\). In particular an
infinite \(H_2\) avoiding \(\sqrt6\) equals \(K_\infty\).

First take \(c=1\). With \(H_2\) finite the same
factorisation and odd-degree descent as in
Corollary~\ref{cor:fields99} work over this fixed number
field. For infinite \(H_2\) only the case with \(\sqrt3\)
needs comment. Start at a coefficient layer containing it,
say \(K_j(\sqrt3)L_{b_0}\). Relative to this layer the
two tower directions are cyclic at each finite step and
have coprime degrees, so the bounds for univariate roots
are unchanged. Descend the three-power direction for
quadratics by Lemma~\ref{lem:odd99f}. In the proof of
Proposition~\ref{prop:quad72}, with the bad primes taken
from this coefficient layer, take
\[
        l=\max\big(\{j+2\}\cup\{r_p:p\in B\}\big).
\]
At each odd prime in \(B\) and at two the old local
degree from \(K_j\) to \(K_l\) is divisible by four.
The odd base change and adjoining \(\sqrt3\) can remove
at most a factor two from its two-part, by the local
degree formula. At odd places unramifiedness persists
under base change. Hence the same local and global tests
apply. The possible quadratic subextension in this
direction is still the first one.

For arbitrary \(c\), \(R_S/cR_S\) is finite with
integer representatives obtained by removing the prime
factors of \(c\) in \(S\). For each coordinate substitute
\(r+cX\) with \(r\) from this finite list and \(X\) in
\(A_H\). Neither the degree nor the variable count
increases. This proves (i). Since
\(A_{H,c}\cap\Q=R_S\), (ii) follows from
Theorems~\ref{th:full99} and~\ref{th:rings99f}.

For (iii), \(8e'+3=c^2(8e+3)\).
For every selected prime multiple at the new input,
the rational target \(d\) of the two squares satisfies
\[
 v_p(d)=v_p(8e'+3)\ge 2v_p(c)\qquad(p\mid c)
\]
by the valuation calculation in Theorem~\ref{th:frontier72}.
Thus \(d/c^2\in R_{T^+}\) is positive and still five
modulo eight. Lemma~\ref{lem:lift72} gives a dense set
of representations in a finite two-power layer with
only \(T^+\) inverted. Multiplication of both coordinates
by \(c\) puts the points in the smaller ring. The first
coordinate \(X\) was already in \(R_{T^+}\).
There are infinitely many selected multiples at every
affirmative input, giving density as before. Conversely
a point in the smaller ring gives an elliptic point
in \(E(H)=\Z P\) and the original rational-subring
argument applies. Injectivity in \eqref{eq:order99}
now recovers the input.
\end{proof}

The change of input cannot in general be suppressed for
this particular polynomial. For \(H=M,\ c=3\) and
\(0\in W_i\), a point on the unmodified \(V_{2,i,0}\)
would require \(v_3(d)=1\). Both square coordinates
are rational modulo \(3 A_H\). Their squares sum to
zero there, so both residues vanish, since the copy of
\(\mathbf F_3\) is a field and minus one is nonsquare.
Then \(d\in9A_H\cap\Q=9R_S\), a contradiction.

\clearpage
\section[The full real tower]{An elliptic curve with no exceptional character in the full real tower}
\label{sec:fields100}

The quadratic exception in Theorem~\ref{th:full99} depends on
the choice of elliptic curve. We change the curve and the
sets of inverted primes, keeping the degrees and numbers of
variables. The new curve has split multiplicative reduction
at two. This changes the distribution relation at two from
a second-order recurrence to a first-order recurrence and
allows a single finite calculation to cover all characters.
Throughout this section put
\[
 M^+=\bigcup_{a,b\ge0}\Q(\zeta_{2^{a+2}3^{b+1}})^+,\qquad
 E_*:\ y^2+uy+y=u^3+u^2+9u+13,\qquad P_*=(1,4).
\]

\begin{theorem}\label{th:fields100}
For every nontrivial primitive even character \(\eta\) of
conductor supported on two and three,
\(L(E_*,\eta,1)\ne0\). Consequently
\[
                 E_*(M^+)=E_*(\Q)=\Z P_* .
\]
\end{theorem}

\begin{proof}
The invariants are \(c_4=-431\) and
\(\Delta=-84800=-2^6\cdot5^2\cdot53\). They are coprime,
so the equation is minimal and the conductor is \(530\).
We use the rational Mordell--Weil computation for Cremona
\(530\mathrm{d}1\), with trivial torsion and free basis
\(P_*\).\footnote{J. Cremona, elliptic curve data, entry
\(530\mathrm{d}1\) in the
\href{https://github.com/JohnCremona/ecdata/blob/master/allgens/allgens.00000-09999}{generator table}
and in the
\href{https://github.com/JohnCremona/ecdata/blob/master/intpts/intpts.00000-09999}{integral point table}.
The latter lists the abscissae \(-1,1,7,11,221\).}
Counting points gives \(a_2=1\) and \(a_3=-1\).
In particular, two is a prime of split multiplicative reduction.

\paragraph{The symbol calculation.}
As in Proposition~\ref{prop:rig72}, take the real part
\(\Phi\) of the Fourier primitive of the associated newform,
with \(\Phi(\infty)=0\), using modularity~\cite{Mod72}.
The rational rank and Kato's implication give
\(\Phi(0)=L(E_*,1)=0\). By comparison of Fourier coefficients,
\[
 \Phi(r/2)+\Phi((r+1)/2)=\Phi(r),\qquad
 \Phi(3r)+\sum_{j=0}^2\Phi((r+j)/3)=-\Phi(r).
\]
In the first identity \(a_{2n}=a_n\) since two divides
the conductor exactly once. We give the full finite
instructions for normalising \(\Phi\). They use only
integer arithmetic and are implemented in
\path{verification100/fields100.py}.

For \(ad-bc=1\) the symbol
\(s(c,d)=\Phi(a/c)-\Phi(b/d)\) depends on the projective
bottom row modulo each of \(2,5,53\). Indeed equality of
these three classes puts the quotient of the matrices in
\(\Gamma_0(530)\). Conversely each class has a primitive
lift. One can use surjectivity of reduction of
\(\mathrm{SL}_2(\Z)\) modulo this squarefree level, by
elementary matrices and the Chinese remainder theorem.
Order the coordinates lexicographically, starting at zero,
by the three ratios \(c/d\) with infinity last in each factor.
There are \(3\cdot6\cdot54=972\) columns.
For each class append the three rows from
\[
 s(c,d)+s(d,-c)=0,\qquad
 s(c,d)=s(c,c+d)+s(c+d,d),\qquad s(c,d)=s(-c,d).
\]
Append \(\Phi(0)=0\), and then the rows for the identity
at two, followed by the rows for the identity at three.
For each identity use \(r=u/v\) with
\(1\le v\le270,\ 0\le u\le\min(3,v/2),\ \gcd(u,v)=1\).
For every argument \(u/v\) in these rows start at
\((c,d)=(0,1)\). While \(v\ne0\), divide \(u=qv+r\)
with \(0\le r<v\), update
\((u,v,c,d)\) to \((v,r,qc+d,c)\), and add the symbol
at the new \((c,d)\). This evaluates the cusp value by
the telescoping rule of Proposition~\ref{prop:rig72}.

Eliminate from the left over \(\mathbb F_{101}\).
The successive ranks after the row at zero, the rows at
two and the rows at three are \(889,955,971\).
Set the sole free coordinate \(969\) to \(2\), back substitute
and take representatives from \([-50,50]\).
These entries lie between \(-4\) and \(4\) and annihilate
all \(4075\) rows over \(\Z\). This certifies a
one-dimensional real kernel. The actual symbols do not all
vanish by the compact harmonic function argument of
Proposition~\ref{prop:rig72}. Denote by \(\phi\) the
normalisation giving this integral vector.

\paragraph{Characters with three-part of conductor at most three.}
Set \(D(r)=\phi(r+1/3)-\phi(r-1/3)\) and \(q=2^{n+2}\).
For \(j=0,\ldots,2^n-1\) use the coefficients
\(\phi(5^j/q)\) and \(D(5^j/q)\) in ascending powers of
\(T\) to form \(\theta_n\) and \(\Theta_n\), respectively.
The preceding calculation gives
\[
\begin{array}{c|rr}
 n&\theta_n&\Theta_n\\ \hline
 0&0&4\\
 1&-2+2T&2-6T\\
 2&-1+2T-T^2&-2+3T+3T^3
\end{array}
\]
For a primitive character \(\chi\) at \(q\), the relevant
half sum for even \(\chi\) is \(\theta_n(\chi(5))\).
For odd \(\chi\), multiply by the nontrivial character
\(\varepsilon\) at three. The half sum for
\(\chi\varepsilon\) is
\(\chi(3)\varepsilon(q)\Theta_n(\chi(5))\) by the
representatives in Theorem~\ref{th:full99}. A half sum
here and below uses one residue from each pair of opposite
units. The usual primitive character formula used in
Proposition~\ref{prop:rig72} applies also when the conductor
shares a factor with the level. The sum on all units of
the character times the Fourier primitive at the rational
cusps equals its nonzero Gauss sum times the central value
for its conjugate. This follows first at positive imaginary
part by the finite Fourier transform, then by passage to
the limit. Evenness of the product character allows the
real primitive in this identity by pairing opposite cusps.

The identity at two gives
\(D(r)+D(r+1/2)=-D(2r)\). Thus for \(n\ge1\) we have
\[
 \theta_n\equiv\theta_{n-1},\qquad
 \Theta_n\equiv-\Theta_{n-1}
               \pmod{T^{2^{n-1}}-1},
\]
by pairing arguments differing by \(1/2\) modulo one.
For \(n\ge3\) both polynomials are nonzero modulo
\((2,T^4-1)\) by the row \(n=2\). The minimal polynomial
\(T^{2^{n-1}}+1\) of \(\chi(5)\) vanishes in this quotient,
so neither evaluation can vanish. For \(n=1,2\) the table
gives nonzero values at \(-1\) and at primitive fourth roots,
respectively. For \(n=0\) only the odd case is required.

\paragraph{Higher conductors at three.}
First take an even primitive character \(\psi\) of conductor
\(m=3^{s+1}\), \(s\ge1\). As in Theorem~\ref{th:fields99},
to prove that the half sum
\(A=\tfrac12\sum_{x\bmod m}\psi(x)\phi(x/m)\)
is nonzero modulo a prime above two, it suffices to find a
unit \(x\) for which the three values at
\(x/m+j/3,\ 0\le j\le2\), have different parities among them.
Indeed the reduction of \(\psi(2)\) has minimal polynomial
\(1+T^{3^{s-1}}+T^{2\cdot3^{s-1}}\) over \(\mathbb F_2\).
Divisibility by this polynomial would force equality of
the three parities in each fibre over the preceding level.

Use \(x=1+im/9\). For \(s=1,2\) take \(i=0,1\),
which gives triples \((0,1,-1)\) and \((0,-2,1)\).
For \(3\le s\le54\) the Euclidean rule above gives a
witness as follows.
\[
\begin{array}{c|l}
 i&s\\ \hline
 1&6,12,13,18,20,24,26,28,32,38,39,46,50\\
 2&44,52,54\\
 0&\text{all remaining indices}
\end{array}
\]
Since \(3^{52}\equiv1\bmod530\), the parabolic translation
in Theorem~\ref{th:fields99} gives period \(52\) for these
tests. Indeed for the reduced fraction \(r=(i+3j)/9=u/v\),
the cusp \(r+1/m\) in coordinates taking \(r\) to infinity
changes by \(-(3^{52}-1)m/v^2\), a multiple of \(530\)
since \(v^2\mid81\mid m\). The conjugated translation fixes
\(r\), so the symbol difference from \(r\) is unchanged.

On replacing \(m\) by \(2^tm\) in the half sum, restricting
to odd \(x\) and keeping the weight \(\psi(x)\), call the
result \(A_t\). The identity at two gives
\(A_1=(1-\psi(2))A\) on excluding the even lifts, then
\(A_t=A_{t-1}\) for \(t\ge2\). The element \(\psi(2)\)
has nontrivial odd order, so all these sums remain nonzero
after reduction. Every even character at \(2^tm\) with this
three-primary conductor has three-part either an even
\(\psi\) as above or \(\psi\varepsilon\).
The additional sign and the values of the two-primary
character on units all reduce to one. This proves
nonvanishing for the remaining characters.

\paragraph{Descent.}
By \cite[Theorem 14.2(2) and Corollary 14.3(2)]{Kato72},
applied as in Proposition~\ref{prop:rig72}, the rank is
one throughout the finite full real layers. Indeed the newform
corresponds to a quotient of \(J_1(530)\) through \(J_0(530)\).
As in Proposition~\ref{prop:rig72}, sum the idempotents over
each nontrivial Galois orbit of characters and clear denominators.
Nonvanishing holds on the entire orbit, including the inverses,
so its rational rank contribution is zero. We check
torsion separately. In the layer of indices \(a,b\), the
inertia fixed fields at three and two are \(K_a,L_b\),
respectively, as in Theorem~\ref{th:full99}. Good reduction
at three puts every prime-to-three torsion point in \(K_a\).
In particular there is no point of order two, since the
cubic for its abscissa has no rational root and \(K_a\)
has two-power degree.

For every odd prime \(l\), inertia at two acts on
\(E_*[l]\) by unipotent matrices, by split multiplicative
reduction and Tate uniformisation~\cite[Appendix C.14]{AEC}.
Indeed on the Tate curve the \(l\)-torsion is generated by
a root of unity and an \(l\)-th root of the Tate parameter,
and inertia fixes the former. The image has order dividing
\(l\), while the inertia image on the layer is a two-group.
Hence all \(l\)-torsion in the layer is fixed by inertia
at two and lies in \(L_b\). For \(l\ne3\) this puts such
points in \(K_a\cap L_b=\Q\). For \(l=3\), reduction at
seven is injective and the residue degree divides \(3^b\).
A nonzero fixed vector of \({\rm Frob}_7^{3^b}\) on
three-torsion implies one for \({\rm Frob}_7\), since
\(T^{3^b}-1=(T-1)^{3^b}\) in characteristic three.
But \(\#E_*(\mathbb F_7)=10\).
This proves torsion freeness. The differences of a point
and its conjugates are torsion by the rank calculation,
so all points are rational.
\end{proof}

\subsection{Counting and existence in three and four variables}

Write \(\nu=(i+e)(i+e+1)/2+e\) for the indexing of
Definition~\ref{def:sur72}. Use the shifted abscissa \(x=u-1\)
and put
\[
 g_*(x)=100+60x+17x^2+4x^3,\qquad
 B_m(x)=10+3x+3(mx-1)^2,\qquad m=40+4\nu .
\]
Define \(C^*_{i,e}\) by the equation of \(E_*\) with
\[
 u=1+7\cdot3^{\nu+3}(1+3X),\qquad y=4+21Y.
\]
For \(r=2,3\) define \(V^*_{r,i,e}\) by
\[
        \left(B_m(x)+\sum_{j=1}^r U_j^2\right)^2=g_*(x),
                     \qquad x=7X.
\]

\begin{theorem}\label{th:ring100}
There are disjoint recursive sets \(T_*^+,T_*^-\) of rational
primes of density zero, with
\(\sum_{p\in T_*^+}p^{-2/3}<\infty\), for which the
following assertions hold simultaneously. Let \(R\) be any
unital subring of \(M^+\) with
\[
 R\cap\Q=\Z[S^{-1}],\qquad
                T_*^+\subseteq S,\qquad S\cap T_*^-=\varnothing.
\]
For every program and input one has
\[
 \# C^*_{i,e}(R)=\#D_{i,e},\qquad
 V^*_{3,i,e}(R)\ne\varnothing\ \Longleftrightarrow\ e\in W_i .
\]
If \(R\) contains \(\mathcal O_{K_\infty}[(T_*^+)^{-1}]\),
then also
\[
 V^*_{2,i,e}(R)\ne\varnothing\ \Longleftrightarrow\ e\in W_i .
\]
In particular all three conclusions hold over
\(\mathcal O_{M^+}[S^{-1}]\). All cubic points are rational.
The quartics are smooth and geometrically integral, and the
affirmative cases in both equivalences give Zariski dense
point sets. Both quartic families have coefficients polynomial
in \(i,e\). The same \(S\) can be chosen recursive of any
prescribed computable relative density in \([0,1]\)
simultaneously in all reduced arithmetic progressions.
\end{theorem}

\begin{proof}
Write \((u_n,y_n)=[n]P_*\) for \(n\ne0\), and let
\(d_n\) be the reduced positive denominator of \(u_n\).
At each prime \(p\) take \(t_p\) to be the order modulo
\(E_{*,1}(\Q_p)\), the formal subgroup of points reducing
to the identity. This definition includes singular
reductions of \(P_*\). The denominator test is
\(p\mid d_n\) exactly when \(t_p\mid n\), and \(t_p>1\).
The ordinate is integral whenever \(u_n\) is integral.
At good primes \(t_p\le2p+1\). At the bad primes and
the two primes needed below the first denominator indices are
\[
\begin{array}{c|rrrrr}
 p&2&3&5&7&53\\\hline
 t_p&6&5&12&10&52.
\end{array}
\]
Indeed start with \(P_*\), take slope \(a=1\) for doubling
and \(a=(y_n-4)/(u_n-1)\) thereafter, and set
\(u_{n+1}=a^2+a-2-u_n,\ y_{n+1}=-(a+1)u_{n+1}+a-5\).
The formal parameter \(t=-u/y\) takes the values
\(33/38\) and \(14/61\) at \([5]P_*\) and \([6]P_*\),
respectively.

\paragraph{Reading the cubic.}
For \(3,7\notin S\), a point \([n]P_*\) in \(\Z[S^{-1}]\)
passes the cubic change of variables precisely when
\[
 n\equiv1\bmod10,\qquad n=1+5k,\qquad
              k\equiv3^{\nu+2}\bmod3^{\nu+3}.
\]
Modulo seven the change requires \(P_*\), giving the first
congruence. Modulo three it also requires \(P_*\).
For \(k\ne0\), with \(h=v_3(k)\), the formal logarithm as in
Lemma~\ref{lem:label72} gives
\[
 u_{1+5k}-1\equiv 10\,k\,\frac{33}{38}\pmod{3^{h+2}}.
\]
Here \(10=2y_1+u_1+1\) is the coefficient of \(t\) after
translation to \(P_*\). Since \(10\cdot11/38\equiv7\equiv1\bmod3\),
the displayed conditions follow. For \(k=0\) the change
fails at three. The listed primes are the only possible
denominators of the inverse substitution. No integral
point of \(E_*\) passes the change, by the abscissae in
the table cited above.

\paragraph{Reading the quartics.}
Every real solution has \(0<x<1/16\) and \(|1/x-m|<1\).
Indeed for \(|x|\ge1/16\) we have
\(B_m\ge 10-3|x|+1728x^2\), whereas
\(\sqrt{g_*}\le10+6|x|+2|x|^{3/2}\) wherever defined.
For \(|x|\le1/16\), write \(H=10+3x\). Then
\[
       \sqrt{g_*}-H=\frac{(8+4x)x^2}{\sqrt{g_*}+H}
\]
lies strictly between \(x^2/3\) and \(x^2/2\) for \(x\ne0\).
At zero \(B_m>\sqrt{g_*}\).
The asserted bounds follow, and conversely \(x>0\)
and \(|1/x-m|<1/4\) imply
\(\sqrt{g_*}>B_m>0\). On \([0,1/16]\),
\((\sqrt{g_*})''\le g_*''/(2\sqrt{g_*})<3\)
and \(B_m''=6m^2\). Hence \(\sqrt{g_*}-B_m\) has
precisely two simple zeros there. They are the only real
zeros of \(B_m^2-g_*\), and the remaining two zeros form a
distinct conjugate pair. As in Lemma~\ref{lem:geom72},
separability of \(g_*\) and \(B_m^2-g_*\) excludes singular
points. Over the geometric function field of \(s^2=g_*\)
the equation \(\sum U_j^2=s-B_m\) is geometrically
integral by rank \(r+1\) after homogenisation. Monicity
in \(U_r\) gives the assertion on the whole hypersurface.

\paragraph{Selecting the indices.}
For each new distinct output of the counting program
request a prime \(\ell>100\) in the cubic congruences
above, with \(u_\ell<1\). These congruences give a reduced
progression by the Chinese remainder theorem.
For each \(e\in W_i\) request infinitely many primes
\(\ell>100\) with
\[
 \ell\equiv241\bmod360,\qquad u_\ell>1,\qquad
 2y_\ell+u_\ell+1>0,\qquad
           |1/(u_\ell-1)-m|<1/4 .
\]
For each request the candidate primes have positive
relative density. The discriminant is negative, so
\(E_*(\mathbb R)\) is connected, and the indicated open
arcs are nonempty. Apply the prime equidistribution argument
of Section~\ref{sec:sel72} to the irrational angle of \(P_*\).
The second list preserves \(P_*\) modulo seven and modulo
eight. For the latter assertion \([6]P_*\) has parameter
in \(2\Z_2\), so \([24]P_*\) has parameter in \(8\Z_2\)
by two formal doublings. Translation by such a point
preserves the affine coordinates of \(P_*\) modulo eight,
even though its reduction is singular. Indeed the addition
formula with \(P_*\) gives integral power series in the
formal parameter at the identity, since \(u(t)-1\)
is \(t^{-2}\) times a unit and the negative powers in the
affine outputs cancel by regularity in characteristic zero.

Apply the finite-stage selection and blocking proof of
Proposition~\ref{prop:select72} to these two lists.
For clarity, the invariant for any finite selected set
\(L\) is that allowing all the primes of the \(d_\ell\),
\(\ell\in L\), adds exactly \([\pm\ell]P_*\) to the
integral affine points. The finite test uses
\(s^2=g_*(u-1)\), checking the inverse ordinate
\((s-u-1)/2\) after enumeration. Its termination and the
eventual success of the test use \cite[Theorem 2.2]{BEG}
and \cite[Lemma 9]{Silverman88} exactly as there.
The canonical height estimate and prime selection with
\(\ell>2^j,\ \sum_{p\mid d_\ell}p^{-2/3}<2^{-j}\)
at stage \(j\) apply unchanged. Begin \(T_*^+\) with
two and the prime supports of the selected denominators,
and \(T_*^-\) with three and seven. For each minimal
realised odd order outside the selected set, under
divisibility, put its least prime into \(T_*^-\).
There is no conflict since \(t_2=6\), \(t_3=5\) and
\(t_7=10\). The finite-stage invariant then shows that
every odd index of an allowed affine point is either
an integral point index or a selected prime up to sign.
The proof of density zero in Proposition~\ref{prop:select72}
applies since \(j(E_*)=c_4^3/\Delta\) is nonintegral,
and the three bad primes are immaterial for the estimate.
Complete \(T_*^+\) to meet every ray class and interpolate
the desired densities by the same recursive procedures.

\paragraph{Descent and lifting.}
Theorem~\ref{th:fields100} makes every elliptic point
rational. In the cubic, the congruence modulo ten makes
the index odd and selects the positive sign on both lists.
The second list has \(k=(\ell-1)/5\equiv3\bmod9\),
so it cannot pass any of the cubic congruences.
The first list is separated by \(v_3(k)=\nu+2\)
and the bijective indexing by \(\nu\).
The cubic therefore has exactly one point for each
distinct output and no other points.

In a quartic let \(s=B_m(x)+\sum U_j^2\).
The associated point \((u,y)=(1+x,(s-u-1)/2)\)
is rational, whence \(X,s\in\Z[S^{-1}]\) and \(y\)
belongs to this ring by its monic equation.
Since \(u\equiv1\bmod7\), the reduction is
\(\pm P_*\), forcing \(n\equiv\pm1\bmod10\).
The interval for \(x\) excludes all integral points and
the whole first list. On the second list the ordinate
is fixed by \(s>0\), and the disjoint intervals identify
\(\nu\). This proves necessity. Conversely for each
selected index in the required second list,
\(x=u_\ell-1\) has \(x/7\in\Z[(T_*^+)^{-1}]\), and
\[
       d=2y_\ell+u_\ell+1-B_m(x)>0,\qquad
                         d\equiv-3\equiv5\bmod8.
\]
Apply Lemma~\ref{lem:lift72} with \(S=T_*^+\).
It gives dense lifts for three squares over the rational
localisation, and for two squares over the allowed
two-power tower. Infinitely many distinct abscissae above
each affirmative input give infinitely many fibres over
the elliptic curve, so the lifts together are Zariski
dense in the hypersurface.
\end{proof}

The same support and the same equations work with or
without \(\sqrt6\). The support condition is essential
to this construction. If \(S\) is finite, descent to
\(E_*(\Q)\) and the finite integral point bound used above
give only finitely many possible elliptic points over
\(\mathcal O_{M^+}[S^{-1}]\). In particular this construction
does not give the asserted representation over the full
ring of integers without localisation.

\section[Short inputs over finite layers]{Ternary quartics over every subring with the prescribed rational support}
\label{sec:fields101}

The last lifting step of Theorem~\ref{th:ring100} needs
a field containing the real tower at two. We replace its
circle by a split conic and put the input condition on
the ordinate of the elliptic curve. This gives rational
lifts, even over the smallest permitted ring, at the cost
of changing how we supply the input. In particular we
obtain a representation by a polynomial in a single
positive integer code of bit length arbitrarily close to
the length of the original input.

Write
\[
   F(u,y)=y^2+uy+y-u^3-u^2-9u-13.
\]
For \(r\ge2,B>0\) define a plane cubic \(C(r,B)\) and an
affine quartic surface \(V(r,B)\) by
\[
 \begin{array}{ll}
 C(r,B):& F(1+21X,4+21(r+BY))=0,\\
 V(r,B):& F(1+21X,4+21(r+BUV))=0 .
 \end{array}
\]
The curve \(F=0\) is \(E_*\) of Theorem~\ref{th:fields100}
with its origin omitted. We keep \(M^+\) from that theorem.

\begin{theorem}\label{th:fields101}
Fix an integer \(d\ge2\), a positive rational \(\epsilon\)
and \(\beta\in\{1,3/2\}\). There are disjoint recursive
sets \(T^+,T^-\) of primes of density zero such that all
the following hold for every unital subring \(R\) of
\(M^+\) with
\[
    R\cap\Q=R_S=\Z[S^{-1}],\qquad
    T^+\subseteq S,\quad S\cap T^-=\varnothing.
\]
This includes \(R=R_S\) and the corresponding localisations
in every finite layer. There are positive integer codes
\(b=b(i,e)\) and \(c=c(i,e)\), computable in polynomial time
in the binary input length, for which
\[
 \#C(b,b^d)(R)=\#D_{i,e},\qquad
 V(c,c^d)(R)\ne\varnothing\quad\Longleftrightarrow\quad e\in W_i .
\]
For fixed \(i\) and binary length \(l\) of \(e+1\), both
codes have bit length at most
\[
              \big(\beta d/(d-1)+\epsilon\big)l+O_i(1).
\]
The same claims hold on replacing the two scalar codes and
their powers by two respective pairs \((r,B)\) with
\(0<r<B\) and
\[
             \log_2 B\le l+\log_2 l+
                          O_i(\log\log(4l)).
\]

All the cubics have only rational points over \(R\).
The quartic surfaces are smooth and geometrically integral,
with no nontrivial action of the additive group over
\(\overline\Q\). On affirmative inputs even their
\(\Z[(T^+)^{-1}]\)-points are Zariski dense.
At every input both equations have rational points integral
at any prescribed finite set of primes outside \(T^+\).
For the two-parameter codes one may prescribe any finite
set of primes whatsoever. Neither equation has a point over
\(\mathcal O_{M^+}\).

The sets can be chosen so that
\(\sum_{p\in T^+}p^{-1/\beta}<\infty\).
One may take \(S\) recursive of any computable relative density
in \([0,1]\) in all reduced progressions. On the same rings
the three representations in Theorem~\ref{th:ring100} also
hold, with the additional ring inclusion in that theorem
still required for its original ternary quartic.
\end{theorem}

For example, choosing \(\beta=1\) and increasing \(d\)
makes the factor in the scalar code length as close to one
as desired. Each choice gives two fixed polynomials in a
single integer parameter. The codes are not claimed to be
polynomials in \(i,e\). The last assertion about the earlier
representations concerns their equations and solution sets.
For \(\beta=1\) we only assert reciprocal summability for
the enlarged positive support.

\begin{proof}
We first describe what the elliptic curve can read.
Use the notation \((u_n,y_n)=[n]P_*\) and \(t_p\) from
Theorem~\ref{th:ring100}. In particular \(t_3=5\) and
\(t_7=10\). We exclude three and seven from \(S\).
A point on either equation gives a point of \(E_*(M^+)\),
hence \(u,y\in R_S\) by Theorem~\ref{th:fields100}.
In both cases its index must satisfy \(n\equiv1\bmod10\)
by reduction modulo seven. Conversely \(n\equiv1\bmod10\)
gives reduction to \(P_*\) at both three and seven, and
\[
        k=(n-1)/5,\qquad
        Y(k)=(y_n-4)/21
\]
has the following property for integers \(k,k'\) with
\(n=1+5k,\ n'=1+5k'\) nonzero:
\begin{equation}\label{eq:iso101}
  Y(k)-Y(k')\equiv k-k'
            \pmod {3^{1+v_3(k-k')}}\qquad (k\ne k').
\end{equation}
Indeed the formal parameter \(t=-u/y\) at \([5]P_*\) is
\(33/38\). At \([5(k-k')]P_*\) it is congruent to
\((k-k')33/38\) modulo \(3^{2+v_3(k-k')}\), by the formal
logarithm as in Lemma~\ref{lem:label72}.
Translation by \([n']P_*\) gives an integral power series
for the ordinate, with coefficient of \(t\) equal to
\(3u_{n'}^2+2u_{n'}+9-y_{n'}\) by the invariant
differential. This coefficient is \(10\) modulo three.
Since \(10\cdot33/(38\cdot21)\equiv1\bmod3\), division
by \(21\) proves \eqref{eq:iso101}.
In particular \(Y(0)=0\) and the map is bijective modulo
each power of three. Every prescribed residue modulo
\(3^h\) for \(Y\) therefore specifies one residue of
\(k\) modulo \(3^h\). If \(k\equiv0\) or \(2\bmod3\),
the corresponding conditions on \(n\) together with
\(n\equiv1\bmod10\) give a reduced progression.
Here the case \(k\equiv2\) gives \(n\equiv2\bmod3\).

Suppose \(B\) is supported on three and inverted primes,
and \(h=v_3(B)>0\). An affine \(R_S\)-point of index
\(n\equiv1\bmod10\) lifts to either equation exactly when
\[
                      Y(k)\equiv r\bmod3^h.
\]
Indeed \(X=(u_n-1)/21\) is then in \(R_S\), and the
other prescribed value is \((Y(k)-r)/B\). It must be
in \(R_S\), even if initially given as a product in \(R\).
For sufficiency set \(U=1\) in the product case.
The integral abscissae listed in Theorem~\ref{th:fields100}
are \(-1,1,7,11,221\). Only \(1\) is one modulo \(21\),
and only \(P_*\) above it has the required ordinate modulo
seven. We use exclusively congruences excluding \(k=0\).

\paragraph{Two short parameters.}
Encode the type (count or existence), \(i\), and \(e\)
as a positive integer \(N\) in binary. For instance start
with a one and the type bit, then give the length of
\(i+1\) in unary with a zero terminator, the binary
digits of \(i+1\), and the binary digits of \(e+1\).
The length \(L\) of \(N\) is \(l+O_i(1)\).
For the two-parameter version let \(H,h,j\) be the
successive lengths in base three of \(N,H,h\).
Use the following string of trits, in order from the
least significant position of the residue:
\[
        2,\quad 1^j0,\quad [h]_3,\quad [H]_3,\quad [N]_3 .
\]
Here the bracketed strings are ordinary most-significant-first
expansions. The lengths read successively make these strings
prefix-free. As the integer \(r\) take their value in the
specified order and put \(B=3^{1+j+1+j+h+H}\).
Thus the indicated residue classes are pairwise disjoint,
\(r\equiv2\bmod3\), and their lengths give the asserted
two-parameter bound. No inverted primes are needed for
these moduli.

\paragraph{One integer parameter.}
We construct a sparse list of primes that can be inverted
without permitting any new odd indices in the blocking
argument. Among the good primes \(p>53\) the condition
\(t_p\) even holds on a subset of positive lower density.
Indeed at seven the group has order ten and \(P_*\) has
order ten, so \(P_*\) is not a double. The four halves
of \(P_*\) form a finite \'etale scheme away from two
and the bad primes, using the elliptic scheme there.
At seven Frobenius has no fixed point on them. The same
holds on a positive density of primes by Chebotarev
in the splitting field. At each such prime the order
is even, since doubling is bijective on an odd cyclic
group. Thus the \(j\)-th prime in the full list with even
order is \(O(j\log(2j))\).

In that list keep the primes \(p_a\) at positions
\[
      \lfloor a^\beta\rfloor(1+\lfloor\log_2 a\rfloor)^4,
                         \qquad a=1,2,\ldots .
\]
They are strictly increasing, satisfy
\(p_a\ll a^\beta\log^5(2a)\), and
\(\sum_a p_a^{-1/\beta}<\infty\) by the lower bound
from their positions alone. We add all of them to \(T^+\).
For any polynomial bound on \(a\) in \(L\) these entries
can be generated in time polynomial in \(L\), by trial
division and addition on the reduced curves.

Choose an integer \(A\ge4\) sufficiently large that
\[
       \frac{d}{d-1}\frac{\beta A}{A-2}
                    < \frac{\beta d}{d-1}+\epsilon.
\]
Use the block \(L^A\le a<(L+1)^A\) of size \(J\).
Choose the least \(s\le J/2\) such that
\(\binom Js\ge2^L\), and take the subset of size \(s\)
of lexicographic rank \(N\), numbering from zero.
Such a size exists since \(J\ge2L\) and
\(\binom{2L}{L}\ge2^L\). The subset can be found by
standard binomial comparisons in polynomial time.
For any fixed \(\delta>0\),
\[
 s\le\left\lceil\frac{(1+\delta)L}{(A-2)\log_2 L}\right\rceil
\]
for large \(L\). Indeed at the size on the right,
\(\binom Js\ge(J/s)^s\) suffices since
\(J\gg L^{A-1}\).

Let \(P\) be the product of the primes in the subset,
multiplying by two if necessary to obtain \(P\equiv2\bmod3\).
Distinct \(N\) give distinct \(P\) by unique factorisation.
Take the least \(j\ge1\) with \(3^{(d-1)j}>P\), and set
\[
               r=3^jP,\qquad B=r^d .
\]
The residue of \(r\) modulo \(3^{dj}\) determines \(j\)
by valuation, then determines \(P\) by its size. In
particular all these congruences are mutually disjoint,
and none meets the two-parameter classes. The bound
\(\log_2 P\le(\beta A/(A-2)+o(1))L\)
follows by the estimate for \(s\) with arbitrarily small
\(\delta\) and the upper bound on \(p_a\).
Since \(\log_2 r\le d\log_2 P/(d-1)+\log_2 3\), this
proves the input bound. The scalar \(r\) is the code
\(b\) or \(c\) according to the type.

\paragraph{Choosing the ring.}
Use the prime requests and finite tests in the proof
of Theorem~\ref{th:ring100}, retaining both original
lists. For each new output of a counting program request
one prime index for each of its two new encodings. For
each affirmative membership input request infinitely
many indices for each of its two encodings. In every
new request take primes \(\ell>100\) with
\(n=\ell\equiv1\bmod10\), the required congruence
on \(Y(k)\), and \(u_\ell<1\). These requests have
positive relative prime density by \eqref{eq:iso101}
and the real equidistribution argument in that theorem.
The real condition prevents any new index from entering
the old quartic. At both kinds of old indices, \(k\ne0\)
and \(k/3^{v_3(k)}\equiv1\bmod3\). At all new indices
this last residue is two by \eqref{eq:iso101}. Thus the
old cubic is unchanged and no old index can enter a new
test. Negative indices of selected primes fail the
congruence modulo ten for the new equations.

For precision, keep the finite-stage invariant using
only the denominators of the selected indices. When
forming the final support, the blocking primes for
unselected realised orders are all of odd order. The
additional primes \(p_a\) of even order are different
from three and seven, so none is blocked. Hence the
same argument still excludes every unwanted odd index
outside the integral points. The summability and density
claims now follow from Proposition~\ref{prop:select72}
and the estimates for the extra list, using the sparsity
of the chosen positions for the density bound.
For the density assertion one may simply bound the
proportion among the first \(m\) primes by the proportion
of selected positions among the first \(m\) integers.
The same enlargement to meet every ray class and the
same interpolation of prescribed densities apply.

The cubic change is invertible over \(\Q\), so one
selected index gives one point. For the quartic,
every nonzero product \(UV\) arising from a selected
index has infinitely many rational lifts over the
smallest ring by multiplying \(U\) by powers of two
and dividing \(V\) by the same powers. Only finitely
many elliptic points give product zero. Infinitely
many distinct fibres with dense point sets give
density in the surface. For a finite list of primes outside \(T^+\), take a
prime index satisfying the required progression, whether
or not requested, larger than all orders at those primes.
The elliptic coordinates are then integral there. The
progression gives integrality after the substitutions at
three and seven. All other primes of \(B\) are in
\(T^+\). For the two-parameter version the only prime
of \(B\) is three, so the finite list can be arbitrary.

\paragraph{Geometry.}
The cubic is smooth. For the quartic, a singular point
would require \(U=V=0\) and a multiple root of
\(F(u,4+21r)\) in \(u\). For \(y=4+21r\ge46\) the
stationary points satisfy \(3u^2+2u+9-y=0\).
They are real with \(|u|\le\sqrt y\). At both,
\[
         F(u,y)\ge y^2-13-2y^{3/2}-y>0.
\]
Thus no singular point exists. The part \(U\ne0\)
is the product of the affine elliptic curve and
\(\mathbb G_m\). Its complement has dimension one,
so the surface is geometrically integral. Any orbit
of the additive group maps constantly to the elliptic
curve, since a map from the affine line extends to the
complete curves and the target has genus one. On each
nonzero product fibre the orbit is constant as well,
since every unit of a polynomial ring over a field is
constant. This proves triviality of the action on a
dense open set, hence everywhere.
\end{proof}

\paragraph{Length limits of this encoding.}
There is a distinction between the two formats even if
all one requires of the codes is that their congruences at
three be disjoint.

\begin{proposition}\label{prop:cost101}
In the scalar format \(B=r^d\), pairwise disjoint balls
\(r+3^{d v_3(r)}\Z_3\), \(r\ge1\), give at most
\(O_d(H^{1-1/d})\) codes with \(r\le H\). This estimate
is \(o(H^{1-1/d})\) if all \(r\) are supported on three
and one fixed set of primes with convergent reciprocal
sum. More generally, if the support satisfies
\(\sum_p p^{-1/\beta}<\infty\) over its primes, for \(\beta\ge1\),
the code count is
\[
                  o\big(H^{(d-1)/(\beta(d-1)+1)}\big).
\]
A length bound \((\beta+1/(d-1))l+O_i(1)\) is therefore
impossible for all inputs at a fixed program under this
support condition. In particular for \(\beta=1\) the infimum of the
leading bit length factors for this scalar encoding is
\(d/(d-1)\). In the two-parameter format with \(B\)
a power of three, one cannot replace the length bound
for \(B\) in Theorem~\ref{th:fields101} by
\(l+\log_2 l+O_i(1)\) while keeping disjoint balls
for all inputs at a fixed program.
\end{proposition}
\begin{proof}
At valuation \(j\) the number is bounded by both
\(3^{(d-1)j}\) and \(H/3^j\). Sum the first bound
up to \(j_0=\lfloor(\log_3 H)/d\rfloor\), the second
above it. Under the support hypothesis the number of
allowable positive integers up to \(x\) is \(o(x^{1/\beta})\),
since the sum of their inverse \(1/\beta\) powers converges
by the Euler product. To see the little-oh assertion, separate
any fixed initial segment and bound the remaining count by
\(x^{1/\beta}\) times the tail of this series. Now put
\(j_0=\lfloor(\log_3 H)/(\beta(d-1)+1)\rfloor\).
For bounded \(j-j_0\) the second bound becomes
\(o((H/3^j)^{1/\beta})\). The tails of the two
geometric sums are uniformly negligible on increasing
the bound on \(|j-j_0|\). This proves the scalar claims
by counting the \(2^{l-1}\) inputs of length \(l\).
For pairs the disjoint residues give
\(\sum 1/B\le1\) by counting classes modulo a common
power of three in each finite subcollection. The
proposed shorter length would contribute \(\gg_i 1/l\)
at each length, a contradiction.
\end{proof}

The finite checks in \path{verification101/fields101.py}
include all differences in \eqref{eq:iso101} for
\(0\le k,k'<27\), the first three auxiliary primes
\(59,397,601\) for \(\beta=1\), and disjointness on
sample residue classes. In particular the prime \(59\)
has order \(64\), giving \(P=59,\ r=3^4\cdot59=4779\)
in the scalar residue construction for \(d=2\).
This last example illustrates residue generation alone.
No assignment of this code to a particular program and
input is used.

\section[Scalar codes without extra inversions]{Scalar codes at the length bound without inverting their prime factors}
\label{sec:three102}

Proposition~\ref{prop:cost101} gives a strict loss in code
length when every prime of the code other than three must
be inverted and the inverted primes have convergent
reciprocal sum. We attain the information bound without
this support condition on the codes. The construction uses
a line through the marked elliptic point. A denominator in
the slope clears all unwanted local conditions while
preserving the one at three. It does not increase the degree
of the ternary quartic.

Set
\[
 Q(x,W)=xW^2+(10+x)W-(10+4x+x^2),\qquad
 x=21X,\qquad H=1+21U .
\]
For a fixed integer \(d\ge2\) and a positive scalar \(b\)
define two polynomials in \(X,U,V\) by
\begin{align}
 G_b&=H^2 Q\big(x,1-21(b+b^d V/H)\big),\label{eq:four102t}\\
 J_b&=H^2 Q\big(x,1-21(b+b^d(V+1/H))\big).
 \label{eq:five102t}
\end{align}
These are integer polynomials also in \(b\). Keep \(M^+\)
of Theorem~\ref{th:fields100} and the enumeration of distinct
outputs in Definition~\ref{def:sur72}.

\begin{theorem}\label{th:three102}
There are disjoint recursive sets \(T^+,T^-\) of primes of
density zero with
\[
                    \sum_{p\in T^+}p^{-2/3}<\infty
\]
and positive integer codes \(b=b_d(i,e)\), computable
in polynomial time in the binary input length for each fixed
\(d\), such that
the following assertions hold for every \(d\ge2\).
For fixed \(i,d\) and binary length \(l\) of \(e+1\),
\[
                  \log_2 b\le\frac{d}{d-1}l+O_{i,d}(1).
\]
In fact there are effective positive integers
\(\alpha_{i,d},\gamma_{i,d}\) with
\begin{equation}\label{eq:scale102t}
 b_d(i,e)=(\alpha_{i,d}e+\gamma_{i,d})\,
     3^{\lfloor\log_{3^{d-1}}(e+1)\rfloor}.
\end{equation}
Let \(R\) be any unital subring of \(M^+\) with
\(R\cap\Q=R_S=\Z[S^{-1}]\), where
\(T^+\subseteq S\) and \(S\cap T^-=\varnothing\).
For \(P_b=G_b\) or \(J_b\) the set
\[
 \big\{X\in R:\ \exists U,V\in R,\ P_b(X,U,V)=0\big\}
\]
is the same set of rational numbers for both polynomials
and all such rings at that label. Its cardinality is \(\#D_{i,e}\).
In particular every computably enumerable set has an
existence test with these three witnesses. When the output
set is infinite the points over \(\Z[(T^+)^{-1}]\) are
Zariski dense. At every input there are rational solutions
integral at any specified finite set of primes. There are
no solutions over \(\mathcal O_{M^+}\).

Both surfaces are geometrically integral. The first has
degree four and singular locus the line \(H=V=0\), which
has no points over the indicated rings. The second is
smooth of degree five. Neither admits a nontrivial algebraic
action of the additive group over \(\overline{\Q}\).
The same supports can be used
for the three earlier representations in
Theorem~\ref{th:ring100}, with its original ring condition
for the ternary sum of two squares. The same choice of
relative densities of \(S\) in reduced progressions is
available.
\end{theorem}

The number counted here is the number of abscissae, not
the number of triples. For fixed \(i,d\) the polynomial can take the ordinary
input \(e\) together with one scale constant on each block
\([3^{(d-1)j},3^{(d-1)(j+1)})\) of \(e+1\). We have
not eliminated this extra datum.
The bound is sharp for disjoint balls of the form in
Proposition~\ref{prop:cost101}, by its \(O_d(H^{1-1/d})\)
estimate without any restriction on prime factors.

\subsection{The slope and two rational lifts}

Write \(F(u,y)\) as in Section~\ref{sec:fields101}.
The polynomial identity
\[
         F(1+x,4+xW)=x Q(x,W)
\]
shows how the elliptic point is recovered. At \(x=0\)
the equation \(Q=0\) gives precisely \(W=1\).
For the notation of Theorem~\ref{th:ring100} put
\[
       n=1+5k,\qquad x_n=u_n-1,\qquad
       W_n=(y_n-4)/x_n,\qquad D(k)=(1-W_n)/21 ,
\]
taking \(W_1=1\). The only other point above \(u=1\)
has index \(-1\), which is never \(1+5k\).

\begin{lemma}\label{lem:slope102t}
For every integer \(k\) the value \(D(k)\) is integral at
three. For \(k\ne k'\) one has
\[
 D(k)-D(k')\equiv k-k'\pmod{3^{1+v_3(k-k')}} .
\]
If \(n\equiv1\bmod10\), then \(D(k)\) is also integral
at seven.
\end{lemma}
\begin{proof}
The point \([n]P_*\) reduces to \(P_*\) at three and
also at seven in the indicated class. Since \(F_y(1,4)=10\),
the branch of the ordinate there is an integral power
series in \(x\) at either prime. Its first derivative is
one. Substitution into \(Q\), or expansion of \(F\),
gives
\[
                         W=1+x/5+O(x^2)
\]
with all coefficients integral there. This proves the two
integrality claims. For \(a=v_3(k-k')\), the translation
argument of \eqref{eq:iso101} applied to the abscissa gives
\[
        x_n-x_{n'}\equiv 10(k-k')\,33/38\pmod{3^{a+2}},
                   \qquad n'=1+5k'.
\]
The linear coefficient of the abscissa at \([n']P_*\)
is \(2y_{n'}+u_{n'}+1\equiv10\bmod3\).
In the divided difference of the series for \(W\) all
terms after \(1/5\) are multiples of three. The result
follows since \(-10\cdot33/(5\cdot38\cdot21)\equiv1\bmod3\).
\end{proof}

\begin{lemma}\label{lem:lifts102t}
Assume \(3,7\notin S\). For a rational number \(z\) integral
at three and seven there are infinitely many \(U\in\Z\)
and corresponding \(V\in R_S\) with
\[
                            z=V/(1+21U).
\]
One can take \(V\in\Z\). If \(S\) contains primes in
every reduced progression then there are also infinitely
many such choices for
\[
                            z=V+1/(1+21U).
\]
For either expression, a rational value obtained at
\(U,V\in R\) is integral at three and seven.
\end{lemma}
\begin{proof}
Write \(z=A/C\) in lowest terms with \(C>0\).
In the first case choose any \(H\equiv1\bmod21\) divisible
by \(C\). In the second take a prime \(p\in S\) satisfying
\[
                Cp\equiv1\bmod21,\qquad Ap\equiv1\bmod C .
\]
These are compatible reduced conditions. There are
infinitely many choices by further congruences avoiding
any finite list. Put \(H=Cp\), \(U=(H-1)/21\) and
\(V=(Ap-1)/(Cp)\in\Z[1/p]\).
Conversely for \(p=3,7\) choose a maximal ideal of \(R\)
containing \(p\), possible since \(1/p\notin R\).
In the corresponding local ring \(H\) is a unit, and its
intersection with \(\Q\) is \(\Z_{(p)}\), since all
integers prime to \(p\) are units but \(p\) is not.
This proves necessity without assuming that every element
of \(R\) is integral at every place over \(p\).
\end{proof}

\subsection{The scalar and the choice of primes}

\begin{proof}[Proof of Theorem~\ref{th:three102}]
First take a positive \(b\) with \(j=v_3(b)>0\) and
\(7\nmid b\). We claim that, provided \(S\) meets every
reduced progression and omits three and seven, the image
under \(X\) in both equations is exactly
\begin{equation}
 \left\{\frac{u_n-1}{21}:
 \begin{array}{l}
  [n]P_*\in E_{*,\mathrm{aff}}(R_S),\quad n\equiv1\bmod10,\\
  D((n-1)/5)\equiv b\bmod 3^{dj}
 \end{array}\right\}.
 \label{eq:image102t}
\end{equation}
Here \(E_{*,\mathrm{aff}}\) denotes the displayed Weierstrass
model with the origin omitted.

In fact \(H\ne0\) over \(R\). The elliptic point recovered
from \(Q\) is rational by Theorem~\ref{th:fields100}.
Thus \(x\in R_S\), and the ordinate is in \(R_S\) as
well by its monic equation. At three and seven use the
local rings in the proof of Lemma~\ref{lem:lifts102t}.
There \(W\) is integral and the point reduces to \(P_*\).
The order ten at seven gives the index condition. The
slope is rational, also when \(x=0\), so that
\[
                         z=\frac{D(k)-b}{b^d}
\]
is rational. Necessity in Lemma~\ref{lem:lifts102t} gives
the displayed congruence. Conversely, at every index in
\eqref{eq:image102t}, the abscissa gives \(X\in R_S\)
by reduction at three and seven. The number \(z\) is
integral there by the congruence, \(7\nmid b\) and
Lemma~\ref{lem:slope102t}. The rational lifts now give
both equations. The same argument for \(G_b\) alone
requires no progression hypothesis on \(S\).

Let \(a\) be the binary length of \(i+1\) and use the integer
\[
       N=2^{2a}(e+1)+2^a(i+1)+2^{a-1}.
\]
Its two-adic valuation determines \(a\), after which the
residue modulo \(2^{2a}\) gives \(i\) and division gives \(e\).
Set
\begin{align*}
 P&=7\cdot3^d(3N+1)-1,\\
 j&=2a+d+10+\lfloor\log_{3^{d-1}}(e+1)\rfloor,\qquad b=3^jP .
\end{align*}
Indeed \(P<100\cdot3^d 2^{2a}(e+1)<3^{(d-1)j}\),
by \(N<2^{2a+2}(e+1)\) and the choice of the offset.
Thus \(P\equiv2\bmod3,\ P\equiv-1\bmod7\), and
\(v_3(P+1)=d\). In a prescribed ball \(b+3^{dj}\Z_3\)
the valuation is \(j\). If two balls meet with the same
\(j\) and different \(d\), divide by \(3^j\). The smaller
of the two precisions \((d-1)j\) exceeds the smaller
of the two \(d\)'s by the definition of \(P\). This
contradicts the valuations of \(P+1\). With \(d\) the
same, the precision determines \(P\) by size, hence the
entire label. Consequently all the balls are disjoint,
including across the different exponents. This is \eqref{eq:scale102t}, since \(P\)
is affine in \(e\). The code is computed by integer
arithmetic in polynomial time for fixed \(d\), and
\[
 \log_2 b\le \log_2 P+\frac{\log_2(e+1)}{d-1}+O_{i,d}(1)
            \le\frac{d}{d-1}l+O_{i,d}(1).
\]

Use the two lists of primes of Theorem~\ref{th:ring100}
and add a third list. For every distinct output of
program \(i\) on \(e\) request one prime index for each
\(d\ge2\), by dovetailing. Require a prime \(\ell>100\)
with \(\ell\equiv1\bmod10,\ u_\ell<1\) satisfying the
ball in \eqref{eq:image102t}. This is a reduced progression
condition together with a nonempty open arc on the real
elliptic curve. Indeed \(D(0)=0\), so Lemma~\ref{lem:slope102t}
gives a permutation modulo every power of three. Here \(k\)
has valuation \(j\) and initial unit digit two, so
\(1+5k\equiv1\bmod3\). The parity of \(k\) can be set
independently. The same prime equidistribution as in
Theorem~\ref{th:ring100} gives positive relative density
for each individual request.

Use exactly the finite selection, tests and blocking of
that theorem with this enlarged schedule. In particular
the invariant at each finite stage concerns the union of
the prime supports of the selected elliptic denominators.
The proof there only uses positive relative density
separately for each request. The summability bound and
the completion to meet every ray class are unchanged.
No prime divisor of a code needs to be inserted.
For the old cubic the initial unit digit of \(k\) is one,
and the same holds at the old quartic requests since
\(\ell\equiv241\bmod360\) there. Thus neither old list
can enter a new ball. New requests cannot enter the
old cubic by the digit, or the old quartics by \(u_\ell<1\).
In both directions the index congruence selects the
positive prime for the counting equations.

There are no further odd indices of allowed affine
points except integral points, by the blocking argument
of Theorem~\ref{th:ring100}. Among the integral abscissae
\(-1,1,7,11,221\), only \(1\) is one modulo \(21\).
The reduction at seven leaves only \(P_*\) there, which
fails the ball since \(D(0)=0\). This also proves the
assertion over \(\mathcal O_{M^+}\) by the same necessity
argument. Distinct selected positive indices give distinct
abscissae, since equal abscissae would give equal or
opposite points in the infinite cyclic group. We obtain
exactly one abscissa per distinct output. To test existence
one may take a program printing all natural numbers on
acceptance and nothing otherwise.

For local solubility at any finite set of primes take a
prime index in the required progression larger than the
orders \(t_p\) at all these primes, regardless of any
request. Its elliptic coordinates are integral there.
Use Lemma~\ref{lem:lifts102t} with \(S\) the complement
of the given finite set enlarged on the excluded side by
three and seven. In particular \(X\) is integral at the
prescribed primes, and both equations have the asserted
rational points.

Finally \(Q=0\) is smooth and geometrically integral.
Away from \(x=0\) it is an open subset of the elliptic
curve, and \(Q(0,W)=10(W-1)\) excludes a component there
and gives a simple point. On \(H\ne0\) both surfaces
are isomorphic to that affine curve times \(\mathbb G_m\).
In \eqref{eq:four102t} restriction to \(H=0\) gives
\(x(21b^d V)^2\), and in \eqref{eq:five102t} it gives
\(x(21b^d)^2\). Thus neither equation has a factor \(H\),
proving geometric integrality. The partial derivative in
\(X\) is nonzero there except when \(V=0\) in the first
equation, where all derivatives vanish because the polynomial
lies in \((H,V)^2\). The highest degrees are four and five,
from \(-x^2H^2\) and \(x(21b^d V H)^2\), respectively.
For the assertion about the additive group take an orbit
through a smooth geometric point with \(xH\ne0\). The map
on the open part of the orbit parameter line where \(H\ne0\)
to the elliptic curve extends to its projective completion
with projective target, and so is constant. In particular
\(x\) is constant. Over this nonzero \(x\) a point with
\(H=0\) would be singular in the first surface and impossible
in the second. Hence the orbit stays in the product and
its \(H\) coordinate is constant as a polynomial with no
geometric zeros. The action fixes a dense open set.

Each selected index gives infinitely many distinct \(H\)
over the smallest ring by Lemma~\ref{lem:lifts102t}.
An infinite set of indices therefore gives density in the
displayed product, hence in the whole surface.
\end{proof}

The checks in \path{verification102/three102.py} compare
\(480\) labels across five choices of \(d\), and verify the
differences of the slope residues for \(0\le k,k'<27\).
The sample \(n=31,\ b=6,\ d=2\) has \(D(6)\equiv6\bmod9\).
It checks both rational lifting identities, using an arbitrary
representative of a reduced class in the second. It does not
assign this index to a program or verify a prime selection.

\subsection{Exactly which sets admit an affine parameter in these models}

We now dispense with the code in \eqref{eq:scale102t}.
This changes which sets of ordinary inputs can be represented.
For a fixed \(d\ge2\) use
\[
 b(e)=3(7e+1),\quad j(e)=v_3(b(e)),\qquad
 \rho(e)= e\bmod 3^{d j(e)-1}\qquad(e\in\mathbb N),
\]
taking the least nonnegative residue. The classes of \(\rho\)
are exactly the indicated progressions. Indeed translating
\(e\) by a multiple of \(3^{d j(e)-1}\) preserves \(j(e)\)
and therefore the modulus itself. In particular
\(\rho(\rho(e))=\rho(e)\).

\begin{theorem}\label{th:affine102t}
Fix \(d\ge2\). For every computably enumerable set
\(W\subseteq\mathbb N\) which is a union of these classes
there are supports \(T^+,T^-\) with the sparseness, ray
class and density conclusions used in Theorem~\ref{th:three102}
such that for every ring in that statement and every
ordinary input \(e\),
\[
 \begin{aligned}
 e\in W&\quad\Longleftrightarrow\quad
      \exists X,U,V\in R,\quad G_{3(7e+1)}(X,U,V)=0\\
 &\quad\Longleftrightarrow\quad
      \exists X,U,V\in R,\quad J_{3(7e+1)}(X,U,V)=0 .
 \end{aligned}
\]
The affirmative points can be made Zariski dense. Alternatively,
for any computably enumerable relation
\(\mathcal D\subseteq\mathbb N^2\) one can prescribe exactly
\(\#\{r:(\rho(e),r)\in\mathcal D\}\) distinct abscissae
at every \(e\), simultaneously in both models.
These supports are chosen afresh for the given prescription.

Conversely, for any \(S\) omitting three and seven and
meeting every reduced progression, and any unital subring
\(R\) of \(M^+\) with \(R\cap\Q=R_S\), the set of possible
abscissae in either model is constant on every class.
For recursive \(S\) with these properties the possible
existence sets as the supports vary are therefore exactly
the computably enumerable unions of classes. They include
a many-one complete set.
\end{theorem}

\begin{proof}
By \eqref{eq:image102t}, the abscissae depend on the single
ball
\[
                     b(e)+3^{dj(e)}\Z_3 .
\]
Two such balls meet precisely when the valuations agree
and the two inputs agree modulo \(3^{dj(e)-1}\). Thus
they coincide or are disjoint, exactly according to \(\rho\).
This proves the converse since the rational solutions
over a recursive localisation can be enumerated and give
the same abscissae as over every permitted \(R\).

For the construction use only one list of prime indices.
For each distinct pair \((a,r)\) enumerated in
\(\mathcal D\) with \(\rho(a)=a\) request one prime for
the ball of \(a\), requiring \(\ell\equiv1\bmod10\).
The ball has positive valuation, so
Lemma~\ref{lem:slope102t} prescribes \(k\equiv0\bmod3\)
and gives a reduced progression for \(\ell=1+5k\).
No initial unit digit needs to be excluded since the
two old lists are not being retained here. All parts
of the selection proof above apply, including exclusion
of integral points. For the existence statement request
all pairs \((a,r)\) with \(a\in W\), \(\rho(a)=a\)
and \(r\in\mathbb N\). This gives density in the
affirmative cases.

For a concrete complete set fix a many-one complete
computably enumerable \(W_0\subseteq\mathbb N\). For each
\(s\ge0\) take the least positive \(h\equiv1\bmod6\)
with \(3^{(d-1)h}>21s+1\) and put
\[
             a_s=\frac{3^{h-1}(21s+1)-1}{7}.
\]
This is an integer since \(3^6\equiv1\bmod7\).
We have \(j(a_s)=h,\ 0\le a_s<3^{dh-1}\), hence
\(\rho(a_s)=a_s\). Distinct \(s\) give distinct \(a_s\)
by taking the valuation first. Use the set
\[
             W=\{e:\rho(e)=a_s\text{ for some }s\in W_0\}.
\]
It is a computably enumerable union of classes. The map
\(s\mapsto a_s\) reduces \(W_0\) to \(W\) in polynomial
time, with
\(\log_2(1+a_s)\le d\log_2(1+s)/(d-1)+O_d(1)\).
In particular, having chosen this support, the two
equations use the affine scalar at \emph{every} ordinary
input, without any promise that it is a code.
\end{proof}

Continue to omit three and seven from \(S\), and for the
quintic assume that \(S\) meets every reduced progression.
More generally a nonzero polynomial scalar \(b(e)\in\Z[e]\)
cannot isolate an affirmative input with \(b(e)\ne0\)
in these two models. In \eqref{eq:image102t} replace
the single congruence by
\[
      D(k)\equiv b(e)\pmod {p^{d v_p(b(e))}}
                             \qquad(p\in\{3,7\}).
\]
The proof using Lemma~\ref{lem:lifts102t} gives this
criterion for every nonzero integer scalar. With a
witness at \(e\), both congruences and both valuations
persist throughout the progression through \(e\) of
modulus \(\prod_{p\in\{3,7\}}p^{d v_p(b(e))+1}\).
Thus the affine-parameter result gives a direct polynomial
for a complete set, but these particular surfaces with
a polynomial scalar cannot represent every computably
enumerable set. For instance the squares contain no
infinite arithmetic progression and a nonzero polynomial
has only finitely many zeros.

\begin{corollary}\label{cor:min102t}
For the quartic alone, in either
Theorem~\ref{th:three102} or Theorem~\ref{th:affine102t},
one may use a positive support consisting exactly of the
prime factors of the denominators of the selected abscissae.
Here we omit the requirement of simultaneous earlier
representations. This support can avoid any prescribed
finite set of primes. One may restrict \(U,V\) to
\(\Z\), leaving only \(X\) in the localisation, with the
same abscissae and density in the infinite cases.
The indicated positive support is minimal under inclusion
for preserving all these abscissae.
\end{corollary}
\begin{proof}
Retain only the requests for the quartic in question.
Take every selected index larger than the orders \(t_p\)
at the prescribed finite set. There is no need to add
two or primes meeting ray classes. Choose the blocking primes anew for these requests and include the prescribed
finite set in it. The new positive support is recursive,
since a prime belongs exactly when its order \(t_p\) is
a selected index. The selection procedure is recursive
even for finitely many requests, by requiring future
indices to exceed \(2^s\) after stage \(s\).
Advance the clock even at stages without a request.
To decide membership at \(p\), simulate through a stage
with \(2^s\ge t_p\).

The first lift in Lemma~\ref{lem:lifts102t} gives both
\(U,V\) integral and infinitely many choices on each
selected fibre. At a selected prime index the denominator
of \(X=(u_\ell-1)/21\) has exactly the same prime
support as that of \(u_\ell\), by reduction at three
and seven. Thus all the asserted abscissae are obtained.
The necessity calculation still applies. Any subring
of \(\Q\) containing a reduced fraction contains the
inverse of every prime in its denominator, by B\'ezout's
identity. This proves minimality for the stated purpose.
\end{proof}

\section[One denominator on a smooth quartic]{One localised coordinate on a smooth ternary quartic}
\label{sec:three103}

We give a different lift of the abscissa on \(E_*\). In
the quartic of Theorem~\ref{th:three102} clearing the
denominator gives a singular line. The new quartic is
smooth, and two of its three variables can still be
restricted to ordinary integers. We count the distinct
values of a quadratic polynomial in the variables.

For positive integers \(r,B\) put
\begin{equation}\label{eq:surface103t}
 \begin{aligned}
 x&=1+BX,\qquad z=21(r+BU),\qquad A=xz,\\
 G_{r,B}(X,U,w)&=(xw)^2+(10+3xz)w-2z^2-xz^3 .
 \end{aligned}
\end{equation}
The shape of this equation comes from using \(xz\) as
the shifted elliptic abscissa and \(x^2w\) as the difference
between the ordinate and its tangent at \(P_*\).

\begin{theorem}\label{th:three103}
Fix \(d\ge2\), \(\beta\in\{1,3/2\}\) and a positive
rational \(\epsilon\). There are disjoint recursive sets
\(T^+,T^-\) of primes of density zero, with
\(\sum_{p\in T^+}p^{-1/\beta}<\infty\), for which the
following statements hold. Use any unital subring \(R\)
of \(M^+\) satisfying
\[
 R\cap\Q=R_S=\Z[S^{-1}],\qquad
              T^+\subseteq S,\qquad S\cap T^-=\varnothing .
\]
For each \(i,e\) there are two encodings \((r,B)\), each
computable in polynomial time in the binary input length.
In both encodings the set of values of \(A\) on \(G_{r,B}=0\)
is a set of exactly \(\#D_{i,e}\) rational numbers, unchanged
for a given encoding when the domain of the three variables
is any set between
\[
              \Z[(T^+)^{-1}]\times\Z^2
                  \quad\text{and}\quad R^3 .
\]
In the two-parameter encoding \(0<r<B\), \(B\) is a power
of three and, for \(l\) the binary length of \(e+1\),
\[
                \log_2 B\le l+\log_2 l+O_i(\log\log(4l)).
\]
In the scalar encoding \(B=r^d\) and
\[
              \log_2 r\le
              \left(\frac{\beta d}{d-1}+\epsilon\right)l+O_i(1).
\]
The coefficients in this case are integer polynomials
in the one scalar \(r\).

The surfaces are smooth and geometrically integral of
degree four. An infinite output set gives Zariski density
already over the smaller domain. There are no points over
\(\mathcal O_{M^+}\). The three older representations of
Theorem~\ref{th:ring100} can be retained, with its original
ring hypothesis for the ternary sum of two squares.
The same choice of computable relative densities of \(S\)
is available. If only the two-parameter encoding is needed,
one may take \(T^+\) to consist just of two and the primes
of the selected elliptic denominators, omitting simultaneous
older representations in this last assertion.
\end{theorem}

Thus for an existence test one can arrange dense solutions
at every affirmative input by printing all natural numbers
upon acceptance. As in Theorem~\ref{th:fields101}, the
scalar encoding uses inverted primes in addition to those
in the elliptic denominators. It does not attain the bound
of Theorem~\ref{th:three102} without those inversions.

\subsection{The elliptic projection}

Write \(F(u,y)\) as in Section~\ref{sec:fields101}. Direct
substitution gives
\[
               F(1+A,4+A+x^2w)=x^2G_{r,B}(X,U,w).
\]
Over \(x\ne0\) the surface is isomorphic to the product
of the affine elliptic curve and \(\mathbb G_m\), by
adjoining \(x\) to the displayed elliptic point. The
inverse is \(z=(u-1)/x,\ w=(y-4-A)/x^2\), followed by
the inverse affine changes. At \(x=0\) the equation is
\(10w-2z^2=0\) and its derivative in \(w\) is ten.
Thus no component is lost, and the entire surface is
smooth and geometrically integral. The term \((xw)^2\)
exhibits degree four. At \(A=0\) the part with \(x\ne0\)
has \(z=0\) and splits into \(w=0\) and \(x^2w=-10\),
mapping to \(P_*\) and \(-P_*\), respectively. The
parabola \(x=0,\ 5w=z^2\) maps to \(P_*\). We will
exclude all of \(A=0\) arithmetically.

In particular the only nonconstant geometric morphisms
from the affine line have image in that parabola or the
line \(z=w=0\). Indeed their projection to the elliptic
curve extends to the projective line and so is constant.
Away from the fibre of \(P_*\), every nonempty fibre is
a multiplicative group, which admits no such morphism.
Consequently no nontrivial action of the additive group
exists on this surface.

Put \((u_n,y_n)=[n]P_*\) as in
Theorem~\ref{th:ring100}, and write
\[
             a(k)=\frac{u_{1+5k}-1}{21}.
\]
The calculation for the abscissa in that theorem, applied
to the difference of two indices as in \eqref{eq:iso101},
gives for \(k\ne k'\)
\begin{equation}\label{eq:iso103t}
       a(k)-a(k')\equiv k-k'\pmod{3^{1+v_3(k-k')}} .
\end{equation}
Indeed the coefficient of the linear term in translation
is \(2y_{1+5k'}+u_{1+5k'}+1\equiv10\bmod3\), and
\(10\cdot33/(38\cdot21)\equiv1\bmod3\). Thus \(a(0)=0\)
and these values permute the residues at each precision.

Assume \(3,7\notin S\) and put \(h=v_3(B)>v_3(r)\). At an \(R\)-point,
\(x\) cannot vanish since \(1/B\notin R\), and \(z=0\)
would give \(r/B\in R\cap\Q\), also impossible.
The projected elliptic point is rational by
Theorem~\ref{th:fields100}, with both coordinates in \(R_S\).
We have
\begin{equation}\label{eq:read103t}
            A/21\in R_S,\qquad A/21\equiv r\bmod 3^h .
\end{equation}
Indeed \(A/21-r\in BR\) and its quotient by \(B\) is
rational. Since \(u_n\equiv1\bmod7\), the reduction is
one of the two distinct points \(\pm P_*\) there.
The order ten at seven gives \(n\equiv\pm1\bmod10\).
Use the sign giving index one modulo ten to read the
abscissa. This choice changes neither \(A\) nor the
congruence. The only integral abscissa in the list of
Theorem~\ref{th:fields100} congruent to one modulo \(21\)
is one, already excluded.

\subsection{Choosing indices and lifting them}

\begin{proof}[Proof of Theorem~\ref{th:three103}]
Use the two-parameter codes of Theorem~\ref{th:fields101}
for counting. They satisfy \(r\equiv2\bmod3\), and
their balls in \eqref{eq:read103t} are disjoint.
Use the scalar counting codes of that theorem with two
modifications. In its auxiliary prime list of good primes
of even order use only primes greater than \(59\).
For the final adjustment of the product modulo three
use \(59\) instead of two, since \(59\equiv2\bmod3\)
and \(t_{59}=64\). Include \(59\) among the inverted
primes. Thus, with \(P\) the adjusted squarefree product,
\[
 r=3^jP,\qquad B=r^d,\qquad P\equiv2\bmod3,
 \qquad P<3^{(d-1)j}.
\]
Choose the least positive \(j\) satisfying the last
inequality and also
\begin{equation}\label{eq:ord103t}
                    3^j>\max_{p\mid P}(2p+1).
\end{equation}
This extra requirement has no effect for sufficiently
large input lengths. In fact the individual primes are
polynomially bounded in the binary length \(L\) of the
encoded integer in that proof. The size \(s\) of the
chosen subset satisfies \(s\gg L/\log(2L)\) by
\(2^L\le\binom Js\le J^s\) with \(J\) polynomial in
\(L\). Its product exceeds every fixed power of \(L\)
eventually. The unchanged length estimates and polynomial
time calculations therefore give both stated bounds.
The disjointness proof uses only that \(j\) is read by
valuation and \(P\) by size, and the fact that \(59\)
is absent from the subset list. The scalar balls have
valuation at least one, separating the two formats.

For each distinct output counted by \(D_{i,e}\), request
one prime \(\ell>100\) in each format with
\[
   \ell\equiv1\bmod10,\qquad
   a((\ell-1)/5)\equiv r\bmod 3^h,\qquad u_\ell<1 .
\]
For the scalar request impose in addition
\begin{equation}\label{eq:plus103t}
                 \ell\equiv1\bmod t_p\qquad(p\mid P).
\end{equation}
These simultaneous conditions have positive relative
density among primes. For the first format,
\eqref{eq:iso103t} gives \(k\equiv2\bmod3\) and
\(\ell=1+5k\equiv2\bmod3\). For the scalar case
\(v_3(k)=j\), so \(\ell\equiv1\bmod3^j\), and
\(v_3(t_p)\le j\) by \eqref{eq:ord103t}. Away from
three the old index and all new conditions simply require
one modulo the respective factors of ten and the \(t_p\).
Hence the intersection is a reduced progression in each
case. The open arc condition is then available by the
prime equidistribution used in Theorem~\ref{th:ring100}.

Retain the old lists of Theorem~\ref{th:ring100} and apply
its selection and blocking procedure as in
Theorem~\ref{th:fields101}, with these requests in place
of the scalar and two-parameter requests there. The
convergent sum for the auxiliary prime list follows by
the same thinning of the even-order primes, which cannot
meet the odd-order blockers. Keep the completion to meet
every ray class. The new requests all have first nonzero
base-three digit of \(k\) equal to two, whereas on both
old lists this digit is one. The new abscissae \(u_\ell<1\)
also fail the old real window. The old lists and the
new ones therefore do not affect one another. By the
odd-order blocking assertion, the necessity result above
allows only the selected primes for the prescribed ball,
up to sign. In particular the sign choice one modulo ten
recovers the positive prime. Opposite points have the same
abscissa and distinct positive indices have different
abscissae. The argument excluding integral points also
applies to \(\mathcal O_{M^+}\).

It remains to lift each selected prime with \(U,w\)
ordinary integers. Write
\[
      A=u_\ell-1=M/N^2,\qquad (M,N)=1,\quad N>0,\qquad
      C=N^3(y_\ell-4-A).
\]
Here \(C\in\Z\). Indeed at each negative valuation of
\(u_\ell\) the Weierstrass equation gives
\(2v_p(y_\ell)=3v_p(u_\ell)\), and at all other primes
the ordinate is integral. Every prime of \(N\) is
in \(T^+\), and \(21\mid M\), \(\gcd(N,21)=1\).

In the first format choose a positive power \(q\) of
two with \(N^2q\equiv1\bmod B\). This is possible since
two generates the units modulo every power of three,
by \(v_3(4^{3^a}-1)=a+1\). Set
\[
                   x=1/(N^2q),\qquad z=Mq,\qquad w=CNq^2 .
\]
These give the assigned elliptic point. Now
\(X=(x-1)/B\in\Z[(T^+)^{-1}]\) and
\(U=(z/21-r)/B\in\Z\) by \eqref{eq:read103t}.
Infinitely many powers give such lifts. This part uses
no auxiliary prime list or ray class completion, so for
it alone the stated smaller support suffices with the
same odd-order blocking argument.

In the scalar format define
\[
       D=\prod_{p\mid P} p^{v_p(M)},\qquad M_1=M/D .
\]
At each \(p\mid P\) condition \eqref{eq:plus103t} gives
reduction to \(P_*\), with \(p\mid M,\ p\nmid N\).
We need the stronger divisibility \(D^2\mid C\).
At these primes the ordinate on the branch through
\(P_*\) has expansion \(4+A+O(A^2)\) with integral
coefficients, since its derivative there is one and
\(F_y(1,4)=10\) is a unit. This proves the claim.
Choose a prime \(q\in T^+\) satisfying
\[
 \begin{aligned}
     N^2 Pq&\equiv D           &&\pmod {3^{dj}},\\
     (M_1/21)q&\equiv3^j      &&\pmod {P^{d-1}} .
 \end{aligned}
\]
The two conditions are reduced and coprime to one another.
Infinitely many choices exist by the ray class condition
over \(\Q\). Put
\[
 x=\frac{D}{N^2 Pq},\qquad z=M_1Pq,\qquad
 w=\frac{C}{D^2}\,N P^2q^2 .
\]
Again \(xz=A\) and \(x^2w=y_\ell-4-A\).
The first congruence gives \(x\equiv1\bmod3^{dj}\),
so \(X=(x-1)/B\) belongs to the claimed localisation
since the primes of \(P\) are inverted. Also
\(z/21\equiv r\bmod 3^{dj}\) by \eqref{eq:read103t}.
The second congruence gives \(z/21\equiv r\bmod P^d\).
Consequently \(U,w\) are ordinary integers, as claimed.

For either format we have infinitely many distinct \(x\)
over each selected elliptic point. An infinite collection
of those points is dense in the curve, proving density
in the product and hence on the surface.
\end{proof}

The finite checks in \path{verification103/three103.py}
use the two-parameter sample \((\ell,r,B)=(11,2,81)\)
and a scalar lifting example \((181,333,333^2)\). The
latter has \(P=37,\ t_{37}=9,\ D=37\) and admits
\(q=17029\) in the two simultaneous congruences. This
small example tests the lifting identities only. In
particular \(37\) is not in the even-order auxiliary list
and the example does not satisfy the code size condition.
The script also checks \(t_{59}=64\) and the three
parts of the boundary \(xz=0\).

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}